%% file: main.tex
\PassOptionsToPackage{unicode,hypertexnames=false}{hyperref}
\PassOptionsToPackage{hyphens}{url}
\PassOptionsToPackage{dvipsnames,svgnames,x11names}{xcolor}
\documentclass[
  11pt,
  a4paper,
]{article}
\usepackage{amsmath,amssymb}
\usepackage{iftex}
\ifPDFTeX
  \usepackage[T1]{fontenc}
  \usepackage[utf8]{inputenc}
  \usepackage{textcomp} 
\else 
  \usepackage{unicode-math} 
  \defaultfontfeatures{Scale=MatchLowercase}
  \defaultfontfeatures[\rmfamily]{Ligatures=TeX,Scale=1}
\fi
\usepackage{lmodern}
\ifPDFTeX\else
\fi
\IfFileExists{upquote.sty}{\usepackage{upquote}}{}
\IfFileExists{microtype.sty}{
  \usepackage[]{microtype}
  \UseMicrotypeSet[protrusion]{basicmath} 
}{}
\makeatletter
\@ifundefined{KOMAClassName}{
  \IfFileExists{parskip.sty}{%
    \usepackage{parskip}
  }{
    \setlength{\parindent}{0pt}
    \setlength{\parskip}{6pt plus 2pt minus 1pt}}
}{
  \KOMAoptions{parskip=half}}
\makeatother
\usepackage{xcolor}
\usepackage[margin=21mm]{geometry}
\usepackage{longtable,booktabs,array}
\usepackage[skip=5pt]{caption}
\usepackage{calc} 
\usepackage{etoolbox}
\makeatletter
\patchcmd\longtable{\par}{\if@noskipsec\mbox{}\fi\par}{}{}
\makeatother
\IfFileExists{footnotehyper.sty}{\usepackage{footnotehyper}}{\usepackage{footnote}}
\makesavenoteenv{longtable}
\usepackage{graphicx}
\makeatletter
\def\maxwidth{\ifdim\Gin@nat@width>\linewidth\linewidth\else\Gin@nat@width\fi}
\def\maxheight{\ifdim\Gin@nat@height>\textheight\textheight\else\Gin@nat@height\fi}
\makeatother
\setkeys{Gin}{width=\maxwidth,height=\maxheight,keepaspectratio}
\makeatletter
\def\fps@figure{htbp}
\makeatother
\providecommand{\tightlist}{%
  \setlength{\itemsep}{0pt}\setlength{\parskip}{0pt}}
\ifLuaTeX
\usepackage[bidi=basic]{babel}
\else
\usepackage[bidi=default]{babel}
\fi
\babelprovide[main,import]{american}
\ifPDFTeX
\else
\fi

\def\languageshorthands#1{}
\usepackage{float}
\usepackage{needspace}
\usepackage{url}
\ifLuaTeX
  \usepackage{selnolig}  
\fi
\usepackage{bookmark}
\usepackage{url} 
\hypersetup{
  pdftitle={Certifying dissipation in driven two-state systems with finite detector calibration},
  pdfauthor={Rongzhen Dai},
  pdflang={en-US},
  colorlinks=true,
  linkcolor={Maroon},
  filecolor={Maroon},
  citecolor={Blue},
  urlcolor={blue},
  pdfcreator={LaTeX via pandoc}}

\title{Certifying dissipation in driven two-state systems with finite
detector calibration}
\author{Rongzhen Dai}
\date{26 November 2026}

\begin{document}
\maketitle

\begin{center}
Independent Researcher, Yangzhou, China\\
ORCID: 0009-0005-7165-0080\\
Correspondence: \texttt{dairongzhen3@gmail.com}
\end{center}

\subsection{Abstract}\label{abstract}
A driven two-state system can return to its initial population while releasing heat to a bath. Delayed readings, reporting errors and uncertain calibration complicate the detection of this dissipation. We derive simultaneous lower confidence bounds on mean bath heat and entropy production for a single-bath drive, using an initially balanced population as the reference condition. Paired readings under known physical inputs constrain unknown reporting errors and detector response rates, even when the detector is imperfectly prepared. A conditional dynamical identity links the calibration and main records to physical population changes, allowing memory between successive executions. Given the physical relaxation clock, control constraints and the stated detector assumptions, the bounds have at least 95\% joint coverage. The method also allows bounded spontaneous departures of the detector from the correct state. In a post hoc comparison of the synthetic confirmation records at 390,000 readings including calibration, three acquired times give a median heat lower bound of \(2.93\times10^{-3}k_BT\), compared with \(2.25\times10^{-3}k_BT\) when three of five acquired times are analyzed. This comparison fixes reading cost rather than execution time. At a departure-rate bound of 0.1 per unit of relaxation time, the closed-drive confirmation gives positive bounds in all 1,000 datasets and its matched equilibrium control gives none. A sufficient sample-size condition connects the remaining observable signal to the cost of certifying dissipation.

\textbf{Keywords:} stochastic thermodynamics; detector calibration; entropy production; finite-data confidence bounds; observation design

\subsection{1. Introduction}\label{introduction}

Repeated thermodynamic experiments produce records of a measurement
device rather than direct access to all physical transitions. The
distinction matters when the detector responds with a delay, when
reported bits can be wrong, or when the states used for calibration are
themselves imperfectly prepared. A driven system may release heat while returning to its initial population. Conversely, an apparent population change may arise partly from the instrument. We ask how much physical dissipation can be certified from finite observation and calibration records, and how those readings should be allocated.

Stochastic thermodynamics decomposes the entropy production of Markov
jump trajectories into system and medium contributions {[}1{]}. Under
local detailed balance the medium contribution corresponds to heat
transferred to the bath; speed-limit inequalities relate population
changes, activity and entropy production {[}2{]}. Time-dependent
moments can provide useful bounds in driven systems {[}3{]}. Variational
inference from short-time currents also addresses time-dependent entropy
production, observation noise and sampling choices {[}4{]}. Harunari,
Fiore and Barato {[}5{]} estimate entropy production rates of
periodically driven networks from visible transitions and waiting times;
their phase-averaged estimate enters a bound with an additional
nonnegative correction term. Bebon and Godec {[}6{]} give nonasymptotic
confidence intervals for stationary means of generalized currents of
geometrically ergodic, time-homogeneous diffusions. Our target instead concerns a finite
driven stage of a two-state jump process, with unknown detector
parameters constrained by finite calibration records. Entropy production
can also be bounded by minimizing over stationary hidden Markov models
compatible with observed waiting-time moments {[}7{]}. These results
establish several routes from dynamical information to thermodynamic
quantities. Using such routes with an imperfect detector requires an
additional step: uncertainty about the observation process must be
propagated to the physical information on which the bound depends.

Finite temporal resolution and finite data can exert competing effects
on entropy estimates {[}8{]}. In noisy single-molecule models, inference
quality can be nonmonotonic in temporal resolution or photon rate
{[}9{]}. Sparse state-space milestones can improve particular
coarse-observation estimators, with a sampling trade-off {[}10{]}. These results motivate comparing observation
times and repetition counts under a fixed budget. Maier, Häsler and
Seifert {[}11{]} restore thermodynamic bounds in stationary Markov
networks with unknown random transition-detection blackouts using
short-time waiting-time distributions and trajectory postprocessing;
their main theorems use infinite statistics, with finite-data
uncertainty left for further work. Here the observations are snapshots
of a dynamically lagged binary detector, and the calibration and
main-data uncertainty are carried into the same finite-sample heat and
entropy guarantee. We compare designs in a reading-limited setting, charging all calibration readings to the budget. 

Calibration without a perfect reference also has established precedents.
Latent-variable methods jointly estimate test errors using populations
with different prevalences, shared test characteristics and conditional
independence {[}12{]}. Preparation and measurement errors can be
separated using high-fidelity single-qubit gates and consecutive
nondestructive measurements {[}13{]}. Our calibration
resource is a classical detector held against a known physical input:
while the input is clamped, the detector corrects a mismatch with the known input. For a detector that cannot leave the matched state, this directional structure produces two observable paired-table identities. If matched-state departures are possible but bounded, a hypothetical detector with the same corrective response but no spontaneous departures (the shadow detector) gives conservative intervals for the same identities. The calibration uses finite confidence regions rather than exact fitted parameters or a reported bit treated as a true detector-state label.

The resulting procedure has three components. First, pairs of readings
bracket a time window during which the physical input is held in one
known state. Using such probes in both directions constrains readout
errors and detector response without requiring a known
detector-preparation error bound. Second, an identity for the detector
response and the incomplete reset links differences in the reported
populations to changes in the physical population for the same
standardized initial condition, even when consecutive main executions
retain state memory. Third, explicit formulas turn the range of physical
population changes consistent with the records into lower bounds for
entropy production and heat. Each evaluated formula gives a valid bound
on the common confidence event, even if numerical optimization is
incomplete. The statistical ingredients are exact binomial confidence
regions and a bounded-observation exponential inequality {[}14,15{]};
the integration with the detector and thermodynamic model is derived
below and in the mathematical appendices. A separate bounded-departure result extends the calibration and response corrections; an explicit detection condition quantifies the remaining signal margin needed for a positive certificate.

The numerical application keeps one physical drive fixed while selecting
among observation subsets. Exploration selects a schedule; new
confirmation records evaluate that fixed choice. We report reading
counts, execution counts and conditional dynamic times separately.

\subsection{2. Physical target and measurement
model}\label{physical-target-and-measurement-model}

\subsubsection{2.1 A standardized driven
process}\label{a-standardized-driven-process}

Let \(X\in\{0,1\}\) denote the physical state and \(p(s)=\Pr(X_s=1)\) its population. Time \(s=\int_0^t r(u)\,du\) is the dimensionless integrated total physical relaxation rate, for a common known positive rate \(r(t)\). A time-dependent physical rate is allowed when this transformation and the constraints in the resulting clock are known. The physical
relaxation clock is an independently known input, distinct from the
detector-response calibration. For the dimensionless energy difference \(x(s)=(E_1-E_0)/(k_BT)\), the upward and downward jump intensities per unit \(s\) are

\[
q(x)=(1+e^x)^{-1},\qquad 1-q(x),\qquad p'=q(x)-p.
\tag{1}
\]

This single-bath rate law obeys local detailed balance. The target
population \(p^*\) solves (1) under the common actual driven control and
the standardized initial law \(p^*(0)=1/2\). The driven stage ends at \(s=R\). The targets, expressed in
units of \(k_BT\) and \(k_B\), respectively, are

\[
\begin{aligned}
Q^*&=-\int_0^R x(s)p^{*\prime}(s)\,ds,\\
\Sigma^*&=Q^*+H(p^*(R))-\log2,\\
H(p)&=-p\log p-(1-p)\log(1-p).
\end{aligned}
\tag{2}
\]

The initial law has maximum binary entropy, so \(Q^*\ge\Sigma^*\ge0\).
Actual experimental executions may begin from different,
history-dependent populations after an imperfect reset. The same target
can still be bounded because their physical forcing is common and (1) is
linear in \(p\). The bound concerns the standardized drive beginning at equal populations; the mean heat of a drive beginning from a different population can have either sign.

The actual control is absolutely continuous on \([0,R]\), with \(|x'|\le K\) almost everywhere and
\(|x(s_i)|\le\epsilon_x\) on a fine, uniform control grid \(s_i=ih_0\), with \(N\) intervals of length \(h_0=R/N\). A preceding reset has duration \(\rho\) and control
magnitude at most \(\epsilon_{\rm reset}\). All main executions share the same actual drive. The bounds specify the available control information, for example a voltage return tolerance at each pulse boundary, including boundaries without detector readings. Given a fully known waveform, (1) and (2) would determine the target. Here the control constraints admit zero drive and hence zero heat, so the observation records supply the additional information needed to certify positive dissipation.

\subsubsection{2.2 Detector dynamics and
readout}\label{detector-dynamics-and-readout}

Joint physical-detector state models provide established
finite-bandwidth corrections {[}16{]}. Here the latent detector state is
\(Z\in\{0,1\}\). It corrects a mismatch with \(X\) at the direction-dependent transition intensity \(\gamma_\uparrow\) or \(\gamma_\downarrow\) (the conditional rate of a correction).
In the basic model, a matched detector stays in its state until a physical transition creates a mismatch. More generally, it may leave the matched state at a nonnegative intensity determined by the history just before a possible jump (predictable), bounded by an externally qualified constant \(\eta\) per unit of \(s\). The bound applies to calibration, reset and driving. Sections 3 and 4.1--4.3 first derive the basic model (\(\eta=0\)); Section 4.4 extends it to \(\eta\ge0\). The reported bit \(Y\) obeys the common binary channel

\[
B(a,b)=\begin{pmatrix}1-a&a\\b&1-b\end{pmatrix},
\qquad d=1-a-b>0,
\tag{3}
\]

with rows indexed by \(Z\) and columns by \(Y\). The false-positive and
false-negative probabilities \(a,b\) are unknown; the contrast in (3)
measures how well the two detector states are distinguished by a single
reported bit. Readout errors are conditionally independent given the
detector states. Reporting does not change the detector dynamics, and neither reading nor detector response changes the physical jump intensities. Figure~\ref{fig:measurement-chain} summarizes the measurement and inference structure.

\begin{figure}[htbp]\centering
\includegraphics[width=0.95\textwidth]{figures/measurement_chain.pdf}
\caption{Physical state, lagged detector and reported bit. The drive acts on the physical system; calibration uses known clamped inputs to constrain the measurement channel. The resulting confidence region is combined with main records to bound physical population changes and dissipation. Here $L_Q$ and $L_\Sigma$ denote the lower bounds on mean heat and entropy production. This is a schematic, not experimental data.}\label{fig:measurement-chain}\end{figure}

For the complete calibration construction, each directional response is
repeatable in a known cycle phase and periodic. Its change between two
phases is bounded by an externally supplied constant times their
shortest distance around the cycle (a Lipschitz bound). The response law
must transfer from clamped probes to the reset and driven experiment.
Calibration probes are independently prepared, with independent random
phase choices and repeatable preparation within each phase. Their
preparation errors can differ by direction and phase. For each clamp direction, the complete probes (phase assignment, preparation, detector evolution and readout) are independent and follow the same law conditional on phase. In particular, when departures are allowed, their conditional law within a phase is repeatable across probes. The deterministic
response identity also accommodates history-dependent transition intensities contained
in a valid operational envelope; the periodic calibration experiment
used here establishes its envelope under the more specific repeatability
assumptions just stated.

\subsubsection{2.3 A closed distribution can conceal intermediate
dissipation}\label{a-closed-distribution-can-conceal-intermediate-dissipation}

For (1), \(p(R)=e^{-R}p(0)+I\), where \(I=\int_0^R e^{-(R-s)}q(x(s))\,ds\).
If the standardized process returns to one half, \(I=(1-e^{-R})/2\). Its
ideal physical endpoint transition matrix is therefore

\[
K_{0R}=\frac12\begin{pmatrix}
1+e^{-R}&1-e^{-R}\\1-e^{-R}&1+e^{-R}
\end{pmatrix},
\tag{4}
\]

the same as under zero control. A closed driven example with positive
heat can consequently have the same ideal physical endpoint-pair law as
equilibrium. Interior population changes supply information that those
endpoints lack. A lagged detector can retain information about the
intervening path, so (4) is a statement about physical endpoints. The
numerical endpoint comparison below concerns the specified
population-displacement certificate.

\subsection{3. Calibration without trusted preparation
labels}\label{calibration-without-trusted-preparation-labels}

\subsubsection{3.1 Paired-table structure}\label{paired-table-structure}

In an up probe the input is held at one, while the detector is intended
to start at zero. Write \(\epsilon^{\rm prep}_\uparrow=\Pr(Z_0=1)\) and
\(S_\uparrow=\exp(-\int_0^\tau\gamma_\uparrow(t)\,dt)\). The latent
paired table has entries \((1-\epsilon^{\rm prep}_\uparrow)S_\uparrow\),
\((1-\epsilon^{\rm prep}_\uparrow)(1-S_\uparrow)\), \(0\), and
\(\epsilon^{\rm prep}_\uparrow\), in order \(00,01,10,11\). Down probes have the
complementary triangular structure. Sections 3.1--3.2 use the triangular table for zero departures. Section 4.4 recovers this structure for a shadow detector when departures are allowed.

For each probe direction \(r\in\{\uparrow,\downarrow\}\), define \(m^{\rm in}_r=E[Y_0]\), \(m^{\rm out}_r=E[Y_\tau]\) and \(m^{\rm pair}_r=E[Y_0Y_\tau]\), with \(\tau\) the probe duration. Write \(r_b=1-b\). Then
conditional readout independence gives

\[
\begin{aligned}
m^{\rm pair}_\uparrow&=r_bm^{\rm in}_\uparrow+am^{\rm out}_\uparrow-ar_b,\\
m^{\rm pair}_\downarrow&=r_bm^{\rm out}_\downarrow+am^{\rm in}_\downarrow-ar_b.
\end{aligned}
\tag{5}
\]

The equations remain valid after mixing phases because the forbidden
latent cell remains zero. Under positive observable separations
\(m^{\rm in}_\downarrow-m^{\rm out}_\uparrow>0\) and \(m^{\rm out}_\downarrow-m^{\rm in}_\uparrow>0\), the
compatible binary readout channel is unique. These are cross-direction sufficient separations, distinct from the monotone marginal changes within each direction. Appendix S2 proves this
sufficient identification result and gives the finite confidence
construction, which preserves all compatible channels whether or not
uniqueness is established.

Each probe independently selects one of the prescribed phase centers
uniformly. Pooled cell counts within each direction then have binomial
marginals. Eight exact binomial (Clopper-Pearson) intervals, each with failure allocation \(\alpha_C/8\), are intersected with table normalization. Here \(\alpha_C\) is the total permitted failure probability for the pooled calibration table. A finite procedure evaluates corner points of the region allowed by the cell intervals and normalization, then propagates these regions through the forbidden-cell equations to an outer rectangle \([a_L,a_U]\times[b_L,b_U]\). It uses 32
conservative interval-tightening steps, preserves the true channel on the
pooled-cell event, and does not require a convergence or root-selection
assertion. A nonpositive lower contrast is declared inconclusive.

\subsubsection{3.2 Phase-resolved response
bounds}\label{phase-resolved-response-bounds}

The start probability denotes an initial report matching the clamped input; the end probability denotes a terminal report differing from it. For an up probe let \(m^{\rm start}_\uparrow=\Pr(Y_0=1)\) and
\(m^{\rm end}_\uparrow=\Pr(Y_\tau=0)\). For a down probe let
\(m^{\rm start}_\downarrow=\Pr(Y_0=0)\) and \(m^{\rm end}_\downarrow=\Pr(Y_\tau=1)\). The
survival probabilities satisfy

\[
S_\uparrow=\frac{m^{\rm end}_\uparrow-b}{1-m^{\rm start}_\uparrow-b},
\qquad
S_\downarrow=\frac{m^{\rm end}_\downarrow-a}{1-m^{\rm start}_\downarrow-a}.
\tag{6}
\]

The unknown preparation errors cancel exactly. The required denominators
are positive when a nonzero fraction begins mismatched; the finite
procedure certifies this from intervals or returns the safe survival
range \([0,1]\).

Within each phase, initial and terminal marginal intervals use the
actual random phase sample size. Conditional binomial validity gives a
simultaneous phase event with failure at most \(\alpha_P\), the allocated phase-calibration failure probability. Survival
bounds yield window-averaged hazards through \(-\log S/\tau\). Each
direction uses at least two equally spaced phase centers, with window
width plus phase spacing no greater than one cycle. The external
phase-variation bound then expands these window intervals to a
whole-cycle operational envelope \([g_-,g_+]\). Appendix S3 gives the geometric expansion. If the phase spacing exceeds the window length, the interpolation allowance is the Lipschitz constant times half the spacing; more phases reduce that allowance but also reduce the per-phase sample count. The channel and response envelope
share the same pooled-cell event: that event is included once in the
total probability budget.

This construction separates preparation uncertainty, binary reporting
error and dynamic response. A finite set of phase measurements supports
a whole-operation envelope through the stated regularity and transport
assumptions; those structural assumptions remain physical inputs to the
procedure.

\subsection{4. From reported contrasts to physical lower
bounds}\label{from-reported-contrasts-to-physical-lower-bounds}

\subsubsection{4.1 Native statistics and a simultaneous data
event}\label{native-statistics-and-a-simultaneous-data-event}

Let \(\mathcal I=(i_0,\ldots,i_m)\) select fine-grid indices with
\(i_0=0\) and \(i_m=N\). For consecutive retained nodes \(u<w\),
execution \(\ell\) supplies

\[
\begin{aligned}
c_{uw}&=e^{-s_u}-e^{-s_w},\\
T_{\ell,uw}&=Y_{\ell,w}-Y_{\ell,u}
 +c_{uw}(Y_{\ell,0}-1/2).
\end{aligned}
\tag{7}
\]

The initial-readout term uses exponential relaxation to correct the dependence on the physical initial population; the detector has its own memory, which is bounded by a separate reset correction. For the \(j\)th retained pair let \(\tilde c_j=c_{i_{j-1},i_j}\). The statistic has magnitude at most \(b_j=1+\tilde c_j/2\). Let \(M\) be the fixed number of main executions and \(\mathcal F_{\ell-1}\) the history before reset \(\ell\). The targeted statistical mean is \(\bar\theta_j=M^{-1}\sum_{\ell=1}^M E[T_{\ell,j}\mid\mathcal F_{\ell-1}]\).
Store both the sample mean \(\bar T_j\) and the raw-square sum
\(V_j=\sum_\ell T_{\ell,j}^2\). When intervals are merged, the statistic
telescopes but its square contains cross terms. Consequently native
retained-pair squares must be accumulated directly.

For main-data error allocation \(\alpha_D\) and a fixed finite grid \(\Lambda\subset(0,1)\), define

\[
\begin{gathered}
r_j=\min_{\lambda\in\Lambda}
\frac{\psi(\lambda)V_j/b_j+b_j\log(2D|\Lambda|/\alpha_D)}{\lambda M},\\
\psi(\lambda)=-\log(1-\lambda)-\lambda.
\end{gathered}
\tag{8}
\]

Here \(D\) is the number of distinct statistics in the event. We include
the direct endpoint statistic, giving \(D=m+1\) except \(D=1\) for an
endpoint-only schedule. Appendix S5 adapts the bounded-observation
exponential inequality {[}15{]} to obtain simultaneous bounds around
the averaged conditional means with failure at most \(\alpha_D\). It proves \(|\bar T_j-\bar\theta_j|\le r_j\) simultaneously for the declared statistics, allowing carryover between executions.

\subsubsection{4.2 The physical increment confidence
set}\label{the-physical-increment-confidence-set}

Use a numerical reference rate \(g_0>1\) and set \(A_0=1-1/g_0\). The proof is deterministic for every such reference once the physical and calibrated envelope conditions hold, so \(g_0=(g_-+g_+)/2\) is a data-driven choice with no extra probability allocation. It minimizes the maximum deviation from the two envelope endpoints, although other terms also depend on \(g_0\). The original simulation used a fixed reference of 20; the subsequent comparisons use the calibrated midpoint. Define
fine physical increments \(\mu_i^*=p^*(s_i)-p^*(s_{i-1})\) and retained
increments \(\nu^*=P\mu^*\), where \(P\) sums the fine cells between
each pair of retained nodes. Thus \(\tilde c_j=(Pc)_j\), with the fine-grid coefficient vector \(c\) defined below. Let \(h_j=(i_j-i_{j-1})h_0\).

The response and reset calculation constructs a matrix \(F\in\mathbb R^{N\times N}\), vectors \(c,v\in\mathbb R^N\) and nonnegative allowances \(J,C_r\) from the protocol bounds and \([g_-,g_+]\). To see the origin, let \(p_\ell,z_\ell\) be the conditional physical and detector populations. The physical equation and the detector equation \(z_\ell'=g_0(p_\ell-z_\ell)+e_\ell\), with \(e_\ell\) bounded by the rate deviation times mismatch probability, combine into \(C_\ell=(p_\ell-1/2)-A_0(z_\ell-1/2)\). This choice cancels the physical relaxation term, giving \(C_\ell'=q-1/2-g_0 C_\ell-A_0 e_\ell\). The matrix \(F\) propagates cell forcing due to the unknown interior control and response deviation; \(v\) accounts for the remaining reset offset. The exact fine-grid identity is \(\mu^*=A_0 E[T^Z_\ell\mid\mathcal F_{\ell-1}]+F\omega_\ell+v C_\ell(0)\), where \(T^Z\) uses latent detector bits in (7), \(|\omega_{\ell i}|\le J\) and \(|C_\ell(0)|\le C_r\). Appendix S4 gives the constants and proof. On the joint main-data and calibration event,

\[
\begin{aligned}
\nu^*\in\mathcal C_{\mathcal I}
=\bigcup_{(a,b)\in\mathcal R}\bigg\{
&\frac{A_0}{1-a-b}
  \left(\bar T-\frac{a-b}{2}Pc+[-r,r]\right)\\
&+PF[-J,J]^N+Pv[-C_r,C_r]\bigg\},
\end{aligned}
\tag{9}
\]

where \(\mathcal R\) is the calibrated channel rectangle. The first term carries sampling and reporting-channel uncertainty; the next two terms carry bounded drive and reset corrections. This outer confidence set encloses all compatible physical increments and can be conservative. The common \((a,b)\) is
retained across all coordinates. The physical fine grid still has \(N\)
cells after observations are removed, so \(PF\) has \(m\) rows and \(N\)
columns. The statistical intervals in (9) use the directly recorded contrasts and squares for the retained pairs.

For \(1-a_U-b_U>0\), the lower support \(\ell(y)=\inf_{\nu\in\mathcal C_{\mathcal I}}y^\mathsf T\nu\) is the smallest linear contrast compatible with (9). It has the explicit form

\[
\begin{aligned}
\ell(y)={}&\min_{(a,b)\in\mathcal V}\frac{A_0}{1-a-b}
\left[y^\mathsf T\bar T-\frac{a-b}{2}y^\mathsf TPc
 -\sum_j|y_j|r_j\right]\\
&-J\|F^\mathsf TP^\mathsf Ty\|_1-C_r|v^\mathsf TP^\mathsf Ty|,
\end{aligned}
\tag{10}
\]

where \(\mathcal V\) contains the four rectangle corners. Box support
gives the absolute-value terms. The remaining expression is
linear-fractional in the common channel parameters with a positive
denominator, so its minimum is attained at a corner.

\subsubsection{4.3 A joint finite-data
certificate}\label{a-joint-finite-data-certificate}

\textbf{Theorem 1.} Assume the physical, reset, observation and
calibration conditions in Sections 2--3 with zero matched-state departure intensity, fixed acquisition counts, and a
schedule chosen independently of confirmation data. Let the usable
calibration satisfy \(1-a_U-b_U>0\) and \(1<g_-\le g_+<\infty\). For
arbitrary possibly data-selected witnesses (finite-valued numerical vectors and a scalar)
\(\widehat y_\Sigma,\widehat y_Q,\widehat\kappa\), with \(\mathbf1\) the vector of ones of length \(m\), report

\[
\begin{aligned}
L_\Sigma&=\max\left\{0,\ell(\widehat y_\Sigma)
 -\frac1{16}\sum_jh_j\widehat y_{\Sigma,j}^2\right\},\\
L_Q&=\max\left\{L_\Sigma,
 \ell(\widehat y_Q+\widehat\kappa\mathbf1)
 -\frac1{16}\sum_jh_j\widehat y_{Q,j}^2
 -\log\cosh(\widehat\kappa/2)\right\}.
\end{aligned}
\tag{11}
\]

Set both lower bounds to zero when essential calibration is unusable or
a finite witness cannot be evaluated. In exact arithmetic,

\[
\Pr\{L_\Sigma\le\Sigma^*,\ L_Q\le Q^*\}
\ge1-\alpha_D-\alpha_C-\alpha_P.
\tag{12}
\]

The same event supports every finite-valued witness and every admissible numerical reference; the reference is not a physical rate estimate. The requirement \(g_->1\) means that the calibrated detector is faster than the physical relaxation clock throughout operation. This construction returns zero when that requirement fails; it is not a physical impossibility theorem for slower detectors. With the
allocation \(\alpha_D=0.03\), \(\alpha_C=0.005\) and \(\alpha_P=0.015\),
the two lower bounds have joint coverage of at least 95\% for each fixed
schedule and physical scenario.

\textbf{Proof.} The three simultaneous confidence events place the true
retained increments in (9). Let \(\sigma\) denote the instantaneous entropy production rate and \(\operatorname{logit}u=\log[u/(1-u)]\). For the physical rate law (1),

\[
\begin{aligned}
\sigma&=(q-p)\{\operatorname{logit}q-\operatorname{logit}p\}
 \ge4(p')^2,\\
\Sigma^*&\ge4\sum_j(\nu_j^*)^2/h_j.
\end{aligned}
\tag{13}
\]

The first inequality follows from
\(d(\operatorname{logit}u)/du=1/[u(1-u)]\ge4\); the second is
Cauchy-Schwarz on each retained interval. This binary bound follows
from rate law (1), complementing general stochastic speed limits {[}2{]}. Completing the
square gives \(4u^2/h\ge yu-hy^2/16\). Taking the support (10) proves
the entropy witness. The identity

\[
\log2-H(1/2+t)
=\sup_{\kappa\in\mathbb R}
\{\kappa t-\log\cosh(\kappa/2)\}
\tag{14}
\]

and (2) give the heat witness. Since \(Q^*\ge\Sigma^*\ge0\), the zero
fallback is valid. The union bound for the three primitive events proves
(12). \(\square\)

A convex quadratic optimization proposes the entropy witness; a scalar search proposes the terminal parameter. The final values are
reevaluated with (10)--(11). Explicit evaluation of the proposed witnesses supplies valid bounds even if optimization is incomplete. The implementation retains zero as a candidate and subtracts a \(10^{-12}\) numerical guard from positive values. Appendix S8.2 describes the numerical checks and their scope.

\subsubsection{4.4 Bounded departures from the matched state}\label{sec:bounded-departures}
An imperfect detector may leave the correct state even when the physical input is held fixed. The paired table then need not be triangular. Rather than treating these departures as additional independent snapshot errors, we introduce a shadow detector driven by the same corrective rates and initial state, with matched-state departures removed. In an up clamp it can only be above or equal to the actual detector state; in a down clamp the ordering reverses. The common readout channel, with positive contrast, preserves this ordering under a shared random readout. If the known upper departure intensity is \(\eta\) and a valid lower corrective intensity is \(g_L\ge0\), the probability of a discrepancy at the end of a probe of duration \(\tau\) is bounded by
\begin{equation}
 d_\eta(g_L)=\frac{\eta}{\eta+g_L}\bigl(1-e^{-(\eta+g_L)\tau}\bigr),\tag{15}\label{eq:discrepancy}
\end{equation}
with value zero at \(\eta=0\), including \(g_L=0\). Starting with \(g_L=0\) gives \(1-e^{-\eta\tau}\). Enlarging the actual paired-cell and phase-marginal intervals by these one-sided discrepancies encloses the shadow detector's probabilities. The original calibration equations (5)--(6) apply to that detector and therefore still bound the actual common readout channel and corrective intensities. A calibrated lower rate can reduce the discrepancy allowance because a departure may be corrected before the terminal read. Appendix S10 specifies the finite iteration, using the original confidence events throughout.

In the main experiment the added departures alter the conditional response equation and the mismatch probability. Let \(\delta_g=\max(|g_0-g_-|,|g_+-g_0|)\), \(\beta=1+g_-\) and \(E_\eta=A_0\eta(1+\delta_g/\beta)\). With the widened calibration, the original allowances are replaced by
\begin{equation}
 J_\eta=J+\frac{E_\eta}{g_0}(1-e^{-g_0h_0}),\qquad
 C_{r,\eta}=C_r+\frac{E_\eta}{g_0}(1-e^{-g_0\rho}).\tag{16}\label{eq:leakage-allowances}
\end{equation}
The bridge identity and the reported main-data statistic are otherwise unchanged. Here \(J,C_r\) are the zero-departure formulas evaluated with the widened corrective-rate envelope.

\textbf{Theorem 2 (bounded departures).} Retain the conditions of Theorem 1 but allow matched-state departures at a predictable intensity bounded by the qualified constant \(\eta\). Require independent calibration probes with a repeatable complete within-phase law (including departures). During reset and driving, departures may depend on history subject to the same upper bound. Use the enlarged calibration of Appendix S10 and substitute \(J_\eta,C_{r,\eta}\) in (9)--(10). For usable calibration evaluate (11) with this support; otherwise report zero. The unconditional coverage statement (12) holds with the same error allocation. The corrective-rate repeatability and calibration-to-operation transfer, the common conditionally independent reporting channel and the known physical clock are retained. The proof in Appendix S10 shows containment on the original three events; there is no additional statistical charge for recovery refinement.

\subsubsection{4.5 A sufficient condition for detection and sample size}\label{sec:detection-condition}
Write \(\ell_\eta\) for the lower support function (10) with the bounded-departure allowances; for \(\eta=0\) it is the original support. For any nonzero contrast direction \(u\), set \(H_u=\sum_j h_j u_j^2\). Maximizing the entropy witness in (11) over nonnegative multiples of \(u\) yields the candidate lower bound
\begin{equation}
 L_\Sigma^{(u)}=\frac{4[\ell_\eta(u)]_+^2}{H_u},\qquad [v]_+=\max(v,0).\tag{17}\label{eq:direction-detection}
\end{equation}
The bound also holds for heat since \(Q^*\ge\Sigma^*\). A positive support in any direction therefore supplies a positive certificate. For a target \(L_*>0\), a sufficient condition is \(\ell_\eta(u)\ge\sqrt{L_*H_u}/2\).

For a single signed coordinate \(u=\pm\mathbf e_j\), where \(\mathbf e_j\) is the \(j\)th coordinate unit vector, let \(S_{\rm sig}\) be an independently justified lower bound for the support computed using the conditional mean in place of the observed mean, with zero main-data radius, valid over allowed histories on the calibration event. Define \(\Delta=S_{\rm sig}-\sqrt{h_jL_*}/2\), \(d_{\min}=1-a_U-b_U\) and retain the statistic magnitude \(b_j\) of Section 4.1. Replacing the main-data event by the conditional Hoeffding event gives the sufficient count
\begin{equation}
 M\ge\frac{8A_0^2b_j^2\log(2D/\alpha_D)}{d_{\min}^2\Delta^2},\qquad\Delta>0.\tag{18}\label{eq:sample-sufficient}
\end{equation}
This is a design condition when its input bounds are available before acquisition (or valid uniformly over the specified calibration outcomes). Its derivation in Appendix S10 uses the same calibration event and a different valid main-data radius. It explains the inverse-square increase in the required count as the observable margin shrinks. It is not a universal minimum detectable physical heat: the margin itself depends on the information about the drive and detector.

\subsection{5. Fixed-drive simulation and acquisition
design}\label{fixed-drive-simulation-and-acquisition-design}
The simulation and analysis code were developed with AI assistance and checked against the explicit Markov kernels, analytical formulas and numerical validation tests. Synthetic records are generated by the specified seeded algorithms.

\subsubsection{5.1 Physical and calibration
settings}\label{physical-and-calibration-settings}

The first numerical example uses the zero-departure detector and four control cells, driven duration \(R=1.5\),
reset duration \(\rho=0.5\), slope bound \(K=4\), and node/reset
tolerances \(0.005\). Two positive triangular pulses are followed by two
negative pulses. A nominal amplitude ratio, fixed before random data
generation, closes the standardized physical population. The exact
waveform and population are used to generate and audit the synthetic
data, while inference receives only the stated bounds. Figure~\ref{fig:protocol} shows the fixed drive and populations. The true node
populations are approximately \((0.5,0.47132046,0.45192329,0.48048314,0.5)\),
and \(Q^*=\Sigma^*\simeq0.03652323\).

\begin{figure}
\centering
\includegraphics[width=0.78\textwidth,height=0.40\textheight,keepaspectratio]{figures/fig1_protocol.pdf}
\caption{Fixed drive used in the numerical study. (a) The piecewise-linear
control satisfies the slope and node constraints. (b) The standardized
population departs from one half and returns. Filled markers show the
selected start, midpoint and end observations. The true trajectory is displayed for interpretation.}\label{fig:protocol}
\end{figure}

The simulated response functions have period two in the normalized relaxation clock, with phase \(\phi\),
\(\gamma_\uparrow(\phi)=20+\sin(3\pi \phi)\) and
\(\gamma_\downarrow(\phi)=20-\cos(5\pi \phi)\), with actual range \([19,21]\).
Inference receives a common external Lipschitz bound \(5\pi\), rather
than the functions or their true range. The reference was fixed at \(g_0=20\) for the original exploration and confirmation; the subsequent audit uses the calibration midpoint and tests reference sensitivity. The true channel has \(a=b=0.02\). Baseline
detector-preparation errors are \(0.05\); an additional calibration
scenario uses direction-dependent phase variation between \(0.02\) and
\(0.08\). These preparation probabilities are not inference inputs.

Every complete dataset contains 60,000 probes in each direction, each
assigned independently to one of eight phase centers. Each probe has two
reads separated by \(\tau=0.06\). Calibration therefore costs 240,000
readings. Main and reset propagation use the declared physical/detector
dynamics with state carryover across main trials. Each Monte Carlo
replicate has its own random streams. The reproducibility archive
records all generating kernels, seeds, sufficient statistics, plans and
outcomes.

\subsubsection{5.2 Selection under a fixed reading
budget}\label{selection-under-a-fixed-reading-budget}

All eight subsets of the five control nodes that retain the beginning
and end are eligible. Total reading budgets are
\(B_{\rm read}=390{,}000\) and \(615{,}000\). If a selected scheme uses
\(k\) readings per main execution, its main count is

\[
M=(B_{\rm read}-240{,}000)/k.
\tag{19}
\]

The physical drive, duration and calibration design are identical across
schemes. The budgets leave 150,000 and 375,000 main readings,
respectively. All candidate counts are integers.

Each of the 16 budget/schedule combinations was evaluated on 200
exploratory datasets. A rule fixed before exploration maximizes the
empirical fifth percentile of \(L_Q\), with declared tie breaks by the
median, fewer readings and lexicographic node order. A nonpositive best
fifth percentile stops progression. Both budgets selected observations
at \(s=0,0.75,1.5\). The complete exploratory results are supplied in the reproducibility archive and summarized in numerical supplement N1 (Table S1 and Figure S1); confirmation did not alter this selection.

At the true populations, the selected schedule has motion lower bound
\(0.02465461\), compared with \(0.02555028\) for all five nodes. It
retains 96.49\% of the five-node motion bound, or 67.50\% of the true
entropy production. Refining exact population information cannot reduce
the motion bound. Finite-data performance under (19), however, depends
jointly on temporal information, main sample size and calibration
uncertainty.

\subsubsection{5.3 Independent confirmation and comparison
quantities}\label{independent-confirmation-and-comparison-quantities}

Confirmation comprises nine fixed scenarios of 1,000 complete datasets
each: selected, five-time and endpoint-only schemes at both budgets; a
selected-scheme equilibrium null at both budgets; and the lower-budget
selected scheme with phase-varying preparation. Every outcome remains in
the denominator, including zero certificates and any unusable
calibration or numerical failure.

At each replicate index, baseline scenarios share calibration. Main
streams with different physical models or different main counts are
independent. The phase-varying preparation scenario shares its selected
main records and has independent calibration. Replicate indices are
independent of each other and of exploration. The nine scenarios are
therefore evaluated individually and are not pooled into 9,000
independent demonstrations.

For each budget, the prespecified comparison is
\(\Delta_i=L_{Q,i}^{(3)}-L_{Q,i}^{(5)}\). It couples two complete
procedures through calibration; different main counts preclude an
interpretation as identical-trajectory treatment effects. We report the
median of these differences with an exact order-statistic interval,
using the 469th and 532nd values among 1,000 sorted differences, and
strict-win counts separately. Lower-bound strength, positive-detection
probability and heat-estimation error are different performance
quantities.

\Needspace{6\baselineskip}
\subsection{6. Results and resource implications}\label{confirmation-results-and-resource-implications}
Table~\ref{tab:base} reports the original confirmation and a stronger fixed-subset reanalysis. The three-time scheme originally yielded positive heat and entropy bounds in all 1,000 datasets at each budget, and neither equilibrium control yielded a positive certificate. The phase-varying preparation case gave 1,000 positive heat bounds with median \(2.680\times10^{-3}k_BT\). For 1,000 successes (or zero successes) in 1,000 replicates, the two-sided exact 95\% binomial intervals are approximately \([0.9963,1]\) (or \([0,0.00368]\)). These intervals describe simulated detection frequency; (12) specifies analytical coverage within each fixed acquisition procedure.

\begin{table}[htbp]\centering\small
\caption{Heat lower bounds for the original fixed reference and the stronger post hoc fixed-subset comparison. Medians are in \(10^{-3}k_BT\). All costs include calibration.}
\label{tab:base}\begin{tabular}{@{}r l r r r@{}}\toprule
Readings & Acquisition / analysis & Main runs & Positive / 1,000 & Median \\\midrule
390,000 & Three / three & 50,000 & 1,000 & 2.698 \\
        & Five / five & 30,000 & 997 & 0.3885 \\
        & Five / fixed three & 30,000 & 1,000 & 2.050 \\
        & Endpoints & 75,000 & 0 & 0 \\
615,000 & Three / three & 125,000 & 1,000 & 3.643 \\
        & Five / five & 75,000 & 1,000 & 1.600 \\
        & Five / fixed three & 75,000 & 1,000 & 3.138 \\
        & Endpoints & 187,500 & 0 & 0 \\\bottomrule\end{tabular}\end{table}

The three-time/five-time median ratios of 6.95 and 2.28 combine acquisition and inference effects. To distinguish them, a post hoc comparison analyzes the same five-time records at the fixed nodes \(0,2,4\), using their directly recorded contrasts and squares and retaining all execution and reading costs. This strengthens all 1,000 five-time bounds at each budget. Holding the analysis fixed, the three-time acquisition gives median ratios of 1.316 and 1.161 relative to the five-acquired/three-analyzed baseline.

\begin{table}[htbp]\centering\small
\caption{Data-driven reference \(g_0=(g_-+g_+)/2\), reanalysis of the same confirmation records. Median lower heat bounds in \(10^{-3}k_BT\); positive counts in parentheses.}
\label{tab:midpoint}\begin{tabular}{@{}r r r r@{}}\toprule
Readings & Three / three & Five / fixed three & Five / five \\\midrule
390,000 & 2.931 (1,000) & 2.253 (1,000) & 0.4723 (998) \\
615,000 & 3.946 (1,000) & 3.398 (1,000) & 1.773 (1,000) \\\bottomrule\end{tabular}\end{table}

Table~\ref{tab:midpoint} gives the data-driven-reference reanalysis. The corresponding median ratios relative to the stronger baseline are 1.301 and 1.161. Median paired-index differences are \(0.693\) and \(0.526\) in units of \(10^{-3}k_BT\), with exact order-statistic intervals \([0.621,0.763]\) and \([0.470,0.605]\); strict wins are 770 and 784. These pairs share calibration but not main trajectories. Both reanalyses use the confirmation records with fixed choices; a data-dependent selection across schedules would require a simultaneous confidence event.

\begin{figure}[htbp]\centering
\includegraphics[width=0.88\textwidth]{figures/fig2_revised.pdf}
\caption{Data-driven-reference reanalysis of the fixed schedules at two total reading budgets. Five-acquired/three-analyzed retains the cost of all five readings and uses only the fixed three-time contrasts. Bars show medians and lines show empirical fifth-to-95th percentiles.}
\label{fig:budget}\end{figure}

Figure~\ref{fig:budget} separates the inference improvement on five acquired readings from the acquisition benefit of allocating more executions to three readings. In the original confirmation, all final heat and entropy bounds cover the generated targets; the sufficient joint event for the three input confidence sets occurs in 981--984 datasets per scenario. The lower-bound magnitude measures strength of certification, rather than accuracy of a heat point estimate.

\subsubsection{6.1 Reading count, executions and dynamic
time}\label{reading-count-executions-and-dynamic-time}

The lower-budget selected scheme needs 50,000 main executions and
120,000 probes: 170,000 total executions and 390,000 readings. The
five-time scheme at the higher budget needs 75,000 main executions,
195,000 total executions and 615,000 readings. Relative to that
higher-budget five-time configuration, the
lower-budget selected configuration reduces readings by 36.6\%, main
executions by one third and total executions by 12.8\%. The strengthened comparison at 390,000 readings gives positive certificates in all fixed-subset reanalyses. The configuration comparison does not establish a minimum budget.

Within the same reading budget, the comparison has a different time
implication. At 390,000 readings, the five-time reference uses 30,000
main executions and 150,000 total executions, whereas the selected
scheme uses 170,000 total executions. At a physical relaxation rate
\(r=100\,\mathrm{s}^{-1}\), with a main cycle and a calibration probe
each allocated \(2/r\) seconds, their basic serial dynamic times are
50.0 and 56.7 minutes. Allocating an additional period to every probe
adds 40 minutes to both. Preparation, switching, communication and
apparatus qualification costs must be included separately when
converting these schedules into an experiment.

The paired-read separation is then 0.6 ms. A one-period phase-randomized
calibration schedule also has a shortest interprobe gap of 1.9 ms; a
two-period schedule gives 21.9 ms. These are explicit operating
requirements derived from the protocol, not measured device
capabilities. The 1,000 Monte Carlo repetitions assess the procedure and
do not multiply the cost of one complete experimental dataset.

\subsubsection{6.2 Sensitivity to external response
information}\label{sensitivity-to-external-response-information}

A secondary analysis fixed before confirmation changes the external
response-variation bound to one, two and four times \(5\pi\) for the
same lower-budget selected records. The same simulated response law satisfies all three Lipschitz bounds. The three median heat lower bounds are
\(0.00269836\), \(0.00066471\) and zero; positive counts are 1,000, 1,000
and zero.

\begin{figure}
\centering
\includegraphics[width=0.79\textwidth,height=\textheight]{figures/fig3_response_bound.pdf}
\caption{Prespecified sensitivity to the external response-variation
bound. Points show the median lower bound and bars show the fifth and
95th empirical percentiles across the same 1,000 datasets. Labels give
positive-certificate counts. The data and the physical detector are
unchanged at all three levels.}\label{fig:response}
\end{figure}

Figure~\ref{fig:response} shows how weaker external response information enlarges the set of physical
increments compatible with the measurements. At the fourfold bound, this
procedure no longer certifies positive dissipation from these records,
although the generated heat is unchanged. The three analyses vary the information supplied to inference while keeping the physical detector fixed.

\subsubsection{6.3 Reference, control and calibration-phase sensitivity}
The same low-budget main records, analyzed with reference values 15, 20 and 25, give median heat lower bounds of 0, 2.698 and 0.939 in units of \(10^{-3}k_BT\), with 7, 1,000 and 1,000 positive certificates. The calibrated midpoint has median 20.156 across datasets and gives 2.931, with 1,000 positive certificates; the corresponding equilibrium null remains zero. All reference choices satisfy the deterministic construction when their calibration is usable. A loose reference can severely reduce strength without invalidating coverage.

For the data-driven midpoint, widening the node tolerance \(\epsilon_x\) from 0.005 to 0.02, 0.05, 0.10, 0.25 and 0.75 gives medians 2.837, 2.657, 2.378, 1.665 and 0.337 in the same units. All 1,000 datasets remain positive at each tested tolerance. This is a change in information about a fixed waveform, not a test of arbitrary larger-amplitude drives. The node tolerance matters strongly, but exact return to zero is unnecessary. For the original low-budget main data, a new calibration simulation using 16 instead of eight equally spaced phase centers and the same 120,000 probes gives a median 3.029; the median response-envelope width is 9.510 versus 9.512. Reducing the interpolation allowance competes with wider individual phase intervals. The phase-count comparison evaluates two fixed allocations; joint optimization of calibration and main repetitions remains a design question.

\subsubsection{6.4 A nonclosing drive and an asymmetric channel}
We fixed a second synthetic design before generating new records: four positive triangular pulses with the original node offsets, slope and reset bounds, the same detector hazards, and reporting errors \(a=0.01,b=0.03\). The reference is the calibration midpoint. The acquisition uses 50,000 main executions, three retained times, and 120,000 paired probes per dataset, with 1,000 new replicate streams. Its standardized final population is 0.4291; true heat and entropy production are 0.04312 and 0.03303 in their respective thermal units. The difference 0.01009 is the terminal entropy deficit. Inference uses the control bounds and the observed data.

\begin{table}[htbp]\centering\small
\caption{New nonclosing, asymmetric-readout scenario: lower-bound distributions in \(10^{-3}\) thermal units; heat in \(k_BT\), entropy in \(k_B\).}\label{tab:nonclosed}
\begin{tabular}{@{}lrrrr@{}}\toprule
Quantity & 5th percentile & Median & 95th percentile & Positive / 1,000 \\\midrule
Heat & 4.292 & 5.464 & 6.834 & 1,000 \\
Entropy production & 2.480 & 3.168 & 3.960 & 1,000 \\\bottomrule\end{tabular}\end{table}

All 1,000 pairs of lower bounds cover their generated targets; 980 datasets satisfy the sufficient joint event for the three input confidence sets. All calibrations and optimizer evaluations are usable. The heat bound is strictly greater than the entropy bound in all datasets (Table~\ref{tab:nonclosed}). This demonstrates the distinct terminal contribution in (11) and the nonzero channel-offset correction; the two bounds quantify distinct physical targets.

\subsubsection{6.5 Bounded departures: synthetic tests and independent-seed confirmation}\label{sec:departure-tests}
We next allow matched detectors to leave the correct state. The two generating departure intensities vary with phase between \(0.5\eta\) and \(\eta\), while corrective intensities retain the range [19,21]. The inference receives only the upper departure bound and the original control and calibration constraints. The physical drive, reset and target heat are unchanged because the detector has no backaction. Every complete dataset uses 50,000 three-time main executions and 120,000 paired probes (390,000 readings). We first evaluate four fixed scenarios with 1,000 datasets each; after inspecting these results, we refine the calibration to account for recovery during the probe. We then fix the three-pass refinement and evaluate it on independently generated closed and equilibrium datasets. A further matched-bound equilibrium test uses the same departure bound, channel and budget as the closed confirmation, with new random streams. Numerical supplement N5 (Tables S3--S4) gives the initial and refined analyses separately.

\begin{table}[htbp]\centering\small
\caption{Bounded-departure results at 390,000 readings. Heat lower-bound medians in \(10^{-3}k_BT\), with positive counts out of 1,000. The initial four rows are reanalyses of fixed records using the recovery refinement; the last three rows use new independent random streams after fixing the procedure.}\label{tab:departures}
\begin{tabular}{@{}llrrr@{}}\toprule
Data & Physical drive & \(\eta\) & Median & Positive \\\midrule
Initial cases & Closed & 0.1 & 0.4787 & 1,000 \\
 & Closed & 0.3 & 0 & 0 \\
 & Equilibrium & 0.3 & 0 & 0 \\
 & Nonclosing & 0.1 & 3.003 & 1,000 \\\midrule
New confirmation & Closed & 0.1 & 0.5014 & 1,000 \\
 & Equilibrium & 0.3 & 0 & 0 \\
 & Equilibrium & 0.1 & 0 & 0 \\\bottomrule\end{tabular}\end{table}

Table~\ref{tab:departures} illustrates the loss of certificate strength in the tested departure scenarios: at \(\eta=0.1\), the new closed-drive confirmation has a median heat lower bound of \(0.5014\times10^{-3}k_BT\); at \(\eta=0.3\), the initial closed-drive analysis yields zero. The nonclosing drive uses asymmetric readout as in Section 6.4. In all seven groups, both refined bounds cover their generated targets in every replicate. The independent closed confirmation at $\eta=0.1$ yields 1,000 positive certificates, while the additional matched equilibrium test yields zero; exact two-sided 95\% binomial intervals for the positive-certification frequencies are $[0.9963,1]$ and $[0,0.00368]$. The separate equilibrium test at $\eta=0.3$ also yields zero positives.

\subsubsection{6.6 Statistical comparison at the same data and cost}\label{sec:statistical-comparison}
For the same archived zero-departure records, we compare the martingale radius in (8) with the conditional Hoeffding radius in Appendix S10.3 (used to obtain Eq.~\eqref{eq:sample-sufficient}), keeping the same calibration set and deterministic corrections. Each yields at least 95\% joint coverage for the heat and entropy bounds. A point-calibration comparator estimates the reporting channel and phase hazards, retains the phase regularity allowance, and uses a normal-approximation (Wald) radius based on the sample standard error, with the failure probability divided among the contrasts (Bonferroni allocation). This last calculation omits calibration sampling uncertainty and does not establish the dependent-execution guarantee.

\begin{table}[htbp]\centering\small
\caption{Median lower heat values in \(10^{-3}k_BT\) for the same archived records and control constraints. The Wald comparator lacks the stated joint coverage theorem.}\label{tab:methods}
\begin{tabular}{@{}lrrr@{}}\toprule
Drive & Joint martingale & Joint Hoeffding & Point calibration/Wald \\\midrule
Closed & 2.931 & 0.6339 & 7.390 \\
Nonclosing & 5.464 & 1.268 & 11.24 \\
Equilibrium & 0 & 0 & 0 \\\bottomrule\end{tabular}\end{table}

The martingale procedure gives stronger lower certification than the range-only rigorous comparator in these examples (Table~\ref{tab:methods}). The point-calibration comparator retains deterministic response and reset allowances; its larger lower values do not establish a joint finite-sample guarantee. To isolate the effect of those allowances, we also evaluate a deliberately misspecified instantaneous-detector comparator: point-correct the reported contrasts for the readout channel, use Bonferroni-Wald radii, and apply the physical motion bound without response or reset allowances. It produces 21 positive values on the 1,000 matched equilibrium datasets at $\eta=0.1$ and 38 on the original 1,000 equilibrium datasets at $\eta=0.3$, versus zero for the refined procedure. These are descriptive false-positive counts, not evidence that nominal 95\% coverage is violated. The full comparison and construction appear in numerical supplement N5.1 (Tables S5--S6).

\subsection{7. Information limiting the certificate}\label{where-the-lower-certificate-loses-strength}
The original low-budget three-time records show that the largest support deductions arise from uncertainty about detector response. At the original final witnesses, mean deductions from response variation during driving and reset are respectively \(3.782\) and \(0.981\), compared with \(2.534\) for the finite-main-data radius and \(0.941\) for control constraints, in units of \(10^{-3}k_BT\). A midpoint-channel reference attributes another \(0.609\) to direct channel width; this attribution depends on the algebraic reference. Figure~\ref{fig:info}(a) displays the exact additive witness accounting. The maximal numerical reconstruction residual is \(6.94\times10^{-18}k_BT\).

Separate, truth-informed calculations in Figure~\ref{fig:info}(b) show the potential value of additional information: supplying the exact conditional main mean raises the original median from 2.698 to 6.026; supplying only the true response range [19,21] raises it to 9.185; supplying the true forcing coordinates raises it to 13.915 (same units). The forcing coordinates include the response to the actual interior control, not merely a detector property. The ideal physical-node functional is 24.655, below the true heat 36.523. The separately recomputed, nonadditive diagnostics identify which additional information could strengthen this functional. Numerical supplement N3 gives the calculation and explains its scope.

\begin{figure}[htbp]\centering
\includegraphics[width=0.94\textwidth,height=0.58\textheight,keepaspectratio]{figures/fig5_information.pdf}
\caption{Information analysis for the fixed-reference results. (a) Mean terms in the final witness reproduce the original lower-bound mean. (b) Separately recomputed truth-informed diagnostics, with empirical 5th--95th percentile ranges. The true heat and perfect-node functional serve as distinct references.}
\label{fig:info}\end{figure}

\subsection{8. Discussion}\label{discussion}
Under a reading-limited design, reducing the number of retained times can permit more repetitions, strengthening the certificate at the same reading cost. At fixed execution count, with noninvasive observation, a five-time record contains the three-time record. A design limited by elapsed time or cycle count therefore requires a separate comparison.

\textbf{Physical qualification.} Finite-bandwidth measurements of two-state charge systems [16] motivate the detector model. Repeated clamp tests across a cycle can assess directional rates, and separate reference-state tests at the actual read separation can assess reporting errors and conditional associations. For bounded matched-state departures, the rate bound must be supported independently in both directions and throughout operation. At a physical relaxation rate of \(100\,\mathrm{s}^{-1}\), \(\eta=0.1\) corresponds to a departure intensity at most \(10\,\mathrm{s}^{-1}\), while the example's corrective rates are approximately 1,900--2,100 \(\mathrm{s}^{-1}\). The 0.6 ms probe separation is an operating requirement. Checking departure rates, reporting independence, noninvasiveness and calibration transfer is additional apparatus qualification, not included in the stated reading budget. The external phase regularity bound requires independent physical or engineering evidence. More calibration phases reduce the geometric interpolation allowance but also reduce the number of probes per phase. Optimizing the allocation among phases, probe durations and main executions remains a device-dependent design question. The explicit signal-margin condition (\ref{eq:sample-sufficient}) clarifies why greater repetition cannot substitute for missing control or response information.

Independent gate or control monitoring could establish the control-node tolerance at every pulse boundary (see Sec. 6.3). A known, time-dependent physical relaxation rate is handled by the integrated clock in Sec. 2.1. Extending the method to an uncertain clock would require enclosures of the contrast coefficients, response/reset constants, interval lengths and control constraints, and any additional confidence allocation.

The results concern standardized physical heat and entropy during the drive; detector, control and reset energy require separate accounting. The finite-sample coverage is for a fixed acquisition design. Device qualification, correlated reporting, an uncertain physical clock and a calibrated full-likelihood comparison are distinct directions for subsequent work.

\subsection{9. Conclusion}\label{conclusion}
For a driven two-state process with a lagged detector, finite paired calibration without trusted detector-preparation labels, a conditional response/reset identity and explicit numerical witnesses give simultaneous lower confidence bounds on mean heat and entropy production with coverage at least 95\%. The closed-drive example establishes positive certification when physical endpoint changes cancel; the nonclosing example separates heat and entropy with asymmetric reporting errors. A coupled calibration extends the result to bounded spontaneous detector departures. Under a fixed reading budget, the lower-bound comparison isolates acquisition effects from changes in inference; the conditional Hoeffding comparator isolates the effect of the main-data radius. The sufficient sample-size condition and sensitivity to calibration and control information identify where additional experimental resources can strengthen a certificate.

\subsection{Data and code availability}\label{data-and-code-availability}
The synthetic data and code supporting the results are supplied in the accompanying supplementary data archive. It includes the generating kernels, inference code, fixed designs, calibration counts, sufficient statistics and all reported numerical outcomes. The accompanying numerical supplement describes the acquisition and diagnostic procedures.

\subsection{Funding and competing interests}
This research received no external funding. The author declares no competing interests.

\subsection{Acknowledgements}\label{acknowledgements}
AI disclosure: ChatGPT (OpenAI) assisted the development and checking of mathematical derivations, simulation and analysis code, literature discovery, and manuscript preparation. Google Gemini was used for author-initiated pre-submission assessment and suggestions for revision. The analytical proofs, executable code and numerical verification procedures are provided in the article and supplementary materials. The author takes responsibility for the content of the article.

\Needspace{6\baselineskip}
\section*{Mathematical appendices}
\subsection{Appendix S1. Physical model, observation model and
target}\label{s1.-physical-model-observation-model-and-target}

\subsubsection{S1.1 Time, control and standardized
thermodynamics}\label{s1.1-time-control-and-standardized-thermodynamics}

Let \(s\) denote cumulative physical relaxation time. The physical state
\(X_s\in\{0,1\}\) has jump intensities

\[
0\xrightarrow{q(x(s))}1,\qquad
1\xrightarrow{1-q(x(s))}0,\qquad
q(x)=\frac1{1+e^x}.
\tag{S1}
\]

Their sum is one. Thus a physical population satisfies \(p'=q-p\). The
physical relaxation clock is assumed independently known: if the dimensional total relaxation rate is known and positive, then \(s=\int_0^t r(u)\,du\), reducing to \(s=rt\) for constant \(r\). The constants below are expressed in \(s\) units. Detector
calibration does not calibrate this physical clock. The dimensionless
control \(x\) is the energy of state 1 relative to state 0, divided by
\(k_BT\).

The driven interval is \([0,R]\). Its actual control is common to all
executions and fixed before the data being analyzed. On a fine control
grid \(s_i=ih_0\), \(i=0,\ldots,N\), \(h_0=R/N\), assume

\[
|x'(s)|\le K,\qquad |x(s_i)|\le\epsilon_x.
\tag{S2}
\]

The control is absolutely continuous on \([0,R]\) and its derivative bound holds almost everywhere; in particular, piecewise-linear continuous drives are permitted. This grid specifies physical control information,
including at nodes that are not observed. The implemented study has
\(N=4\).

Every main execution is preceded by a reset interval \([-\rho,0]\) with
\(|x(s)|\le\epsilon_{\rm reset}\). The initial joint state of \(X\) and the
detector may depend arbitrarily on preceding executions. A finite reset
does not imply exact equilibration.

The target population \(p^*\) solves (S1) under the common main control
with \(p^*(0)=1/2\). Define the dimensionless mean heat delivered to the
bath and the physical entropy production by

\[
\begin{aligned}
Q^*&=-\int_0^R x(s)p^{*\prime}(s)\,ds,\\
\Sigma^*&=Q^*+H(p^*(R))-\log2,\\
H(p)&=-p\log p-(1-p)\log(1-p).
\end{aligned}
\tag{S3}
\]

These definitions use the standard entropy balance {[}1{]} and the
heat sign convention for locally detailed-balanced rates {[}2{]}. Heat is in \(k_BT\) units and
entropy production in \(k_B\) units. Because \(H(p)\le\log2\),
\(Q^*\ge\Sigma^*\ge0\). This relation uses the maximum-entropy
standardized initial population. It is not a statement about heat from
an arbitrary actual initial distribution, or about the combined energy
costs of physical resets, detector operation and control.

Let \(\mathcal F_{\ell-1}\) contain the complete experimental history
before reset \(\ell\). Write
\(p_\ell(s)=E[X_{\ell,s}\mid\mathcal F_{\ell-1}]\) and
\(u_\ell=p_\ell-1/2\). With \(f(s)=q(x(s))-1/2\), the exact
main-interval identity is

\[
p^*(s)-\frac12=u_\ell(s)-u_\ell(0)e^{-s}.
\tag{S4}
\]

Both sides solve the same affine population equation and vanish
initially. Thus a common standardized target can be inferred without
treating actual executions as independent or exactly prepared at one
half.

\subsubsection{S1.2 Dynamic detector and reporting
channel}\label{s1.2-dynamic-detector-and-reporting-channel}

The detector state \(Z_s\in\{0,1\}\) corrects toward the physical state:
when \((X,Z)=(1,0)\) it jumps upward at hazard \(\gamma_\uparrow\), and
when \((X,Z)=(0,1)\) it jumps downward at hazard \(\gamma_\downarrow\).
For the basic result in Appendices S1--S9, a matched detector has no spontaneous jump. Appendix S10 extends the result to bounded matched-state departures. Reporting does not change the detector dynamics. Detector dynamics and readout do not change the physical intensities in (S1). A delayed
detector can therefore miss or merge physical transitions.
Finite-bandwidth two-state observation models have this established
motivation {[}16{]}.

At a reading time the reported bit \(Y\) has the channel

\[
B(a,b)=
\begin{pmatrix}1-a&a\\ b&1-b\end{pmatrix},\qquad
d=1-a-b>0,\qquad o=\frac{a-b}{2}.
\tag{S5}
\]

Rows index \(Z\) and columns index \(Y\). Consequently,
\(E[Y-1/2\mid Z]=d(Z-1/2)+o\). The same \(a,b\) apply to both times of a
calibration probe, both probe directions, every phase and all main
records. Snapshot errors are conditionally independent given the latent
states. In particular, the paired calibration factorization below
assumes more than correct single-reading error probabilities.

For the calibrated procedure, \(\gamma_\uparrow(\phi)\) and
\(\gamma_\downarrow(\phi)\) are repeatable periodic functions of phase,
with known period \(T_c\). Supplied circular Lipschitz bounds are

\[
|\gamma_r(\phi)-\gamma_r(\phi')|
\le \mathsf L_r\,\operatorname{dist}_{T_c}(\phi,\phi'),
\qquad r\in\{\uparrow,\downarrow\}.
\tag{S6}
\]

The same response laws must apply during the clamped probes and
operational resets and main intervals. This transfer assumption and the
external \(\mathsf L_r\) are model information, not conclusions obtained from
finitely many probes.

The deterministic bridge in S4 remains valid for history-dependent,
asymmetric response hazards if a valid envelope holds uniformly over all
operational histories. The finite phase-calibration procedure in S2--S3
establishes such an envelope under the repeatable phase model just
stated. It does not establish an envelope for arbitrary additional
history dependence.

\subsubsection{S1.3 Notation used in the
construction}\label{s1.3-notation-used-in-the-construction}

\begingroup\small\setlength{\LTpre}{3pt}\setlength{\LTpost}{3pt}
\begin{longtable}[]{@{}
  >{\raggedright\arraybackslash}p{(\columnwidth - 2\tabcolsep) * \real{0.5000}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 2\tabcolsep) * \real{0.5000}}@{}}
\caption{Symbols used in the mathematical appendices.}\\
\toprule\noalign{}
\begin{minipage}[b]{\linewidth}\raggedright
Symbols
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Meaning
\end{minipage} \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
\(X,Z,Y\) & Physical state, dynamic detector state and reported bit \\
\(\eta,A_{\rm rsp}\) & Matched-state departure-rate upper bound and zero-departure response forcing allowance \\
\(a,b,d,o\) & Reporting errors, contrast and centered offset \\
\(g_-,g_+,g_0,A_0\) & Operational response envelope, reference rate and
\(1-1/g_0\) \\
\(c,F,v,J,C_r\) & Fine-grid standardization, response and reset
quantities derived in S4 \\
\(\mathcal I,P,h_j\) & Retained nodes, aggregation matrix and
retained-interval lengths \\
\(\mu^*,\nu^*\) & Fine and retained physical increments, with
\(\nu^*=P\mu^*\) \\
\(\bar T_j,V_j,r_j\) & Native statistic mean, raw-square sum and
confidence radius \\
\(\alpha_C,\alpha_P,\alpha_D\) & Paired-cell, phase-marginal and
main-data failure allocations \\
\end{longtable}
\endgroup

\subsection{Appendix S2. Paired calibration with unknown
preparation}\label{s2.-paired-calibration-with-unknown-preparation}

\subsubsection{S2.1 Probability tables and what the preparation error
means}\label{s2.1-probability-tables-and-what-the-preparation-error-means}

An upward probe holds the physical input at 1. Its intended detector
preparation is 0, but \(\epsilon^{\rm prep}_{\uparrow j}=P(Z_0=1)\) is unknown at
phase \(j\). A downward probe holds the physical input at 0 and has
unknown preparation error \(\epsilon^{\rm prep}_{\downarrow j}=P(Z_0=0)\).
Preparation may differ between directions and phases.

Two readings bracket a window of width \(\tau\) centered at phase
\(\phi_{rj}\). The survival probability for an initially mismatched
detector is

\[
S_{rj}=
\exp\left[-\int_{\phi_{rj}-\tau/2}^{\phi_{rj}+\tau/2}
\gamma_r(t)\,dt\right].
\tag{S7}
\]

Correction is absorbing while the physical input is clamped. The latent
tables, with initial and terminal detector states indexing rows and
columns, are therefore

\[
\begin{aligned}
\mathcal P^Z_\uparrow&=
\begin{pmatrix}
(1-\epsilon^{\rm prep}_\uparrow)S_\uparrow&
(1-\epsilon^{\rm prep}_\uparrow)(1-S_\uparrow)\\
0&\epsilon^{\rm prep}_\uparrow
\end{pmatrix},\\
\mathcal P^Z_\downarrow&=
\begin{pmatrix}
\epsilon^{\rm prep}_\downarrow&0\\
(1-\epsilon^{\rm prep}_\downarrow)(1-S_\downarrow)&
(1-\epsilon^{\rm prep}_\downarrow)S_\downarrow
\end{pmatrix},\\
\Pi_r&=B^\mathsf T\mathcal P^Z_r B.
\end{aligned}
\tag{S8}
\]

The phase subscript is suppressed in (S8). The observed pair table
\(\Pi_r\) is indexed by \((Y_0,Y_\tau)\). An initial wrong report
combines preparation error and reporting error; it is not a trusted
preparation label.

For later use, let \(m^{\rm start}_r\) be the probability that the initial reported bit matches the clamped physical input, and \(m^{\rm end}_r\) the probability of a terminal report that differs from that input. Then

\[
\begin{array}{ll}
m^{\rm start}_\uparrow=a+d\epsilon^{\rm prep}_\uparrow,&
m^{\rm end}_\uparrow=b+d(1-\epsilon^{\rm prep}_\uparrow)S_\uparrow,\\
m^{\rm start}_\downarrow=b+d\epsilon^{\rm prep}_\downarrow,&
m^{\rm end}_\downarrow=a+d(1-\epsilon^{\rm prep}_\downarrow)S_\downarrow .
\end{array}
\tag{S9}
\]

No external upper bound on either preparation error enters inference.

\subsubsection{S2.2 A sufficient population identifiability
condition}\label{s2.2-a-sufficient-population-identifiability-condition}

The paired information can separate the channel even though the initial
marginal alone cannot. For a pooled table define \(m^{\rm in}_r=E[Y_0]\),
\(m^{\rm out}_r=E[Y_\tau]\), \(m^{\rm pair}_r=E[Y_0Y_\tau]\) and
\(C_r^{\rm pair}=m^{\rm pair}_r-m^{\rm in}_rm^{\rm out}_r\). Let \(r_b=1-b\). The forbidden latent
cell in each probe direction implies

\[
\begin{aligned}
m^{\rm pair}_\uparrow&=r_bm^{\rm in}_\uparrow+am^{\rm out}_\uparrow-ar_b,\\
m^{\rm pair}_\downarrow&=r_bm^{\rm out}_\downarrow+am^{\rm in}_\downarrow-ar_b,\\
C_\uparrow^{\rm pair}&=(m^{\rm in}_\uparrow-a)(r_b-m^{\rm out}_\uparrow),\\
C_\downarrow^{\rm pair}&=(m^{\rm out}_\downarrow-a)(r_b-m^{\rm in}_\downarrow).
\end{aligned}
\tag{S10}
\]

These identities survive mixtures over phase: every latent upward table
has the same forbidden cell, as does every downward table.

A sufficient observable separation condition is
\(H_g=m^{\rm in}_\downarrow-m^{\rm out}_\uparrow>0\) and \(D_g=m^{\rm out}_\downarrow-m^{\rm in}_\uparrow>0\).
For this identification proof, put \(u=m^{\rm in}_\uparrow-a\ge0\) and \(w=r_b-m^{\rm in}_\downarrow\ge0\). Equation
(S10) becomes \(C_\uparrow^{\rm pair}=u(w+H_g)\) and
\(C_\downarrow^{\rm pair}=w(u+D_g)\). Eliminating \(w\) gives

\[
H_gu+\frac{C_\downarrow^{\rm pair}u}{u+D_g}
-C_\uparrow^{\rm pair}=0.
\tag{S11}
\]

The left side has derivative
\(H_g+C_\downarrow^{\rm pair}D_g/(u+D_g)^2>0\) on \(u\ge0\). Under the
model, it therefore has one admissible root. Recover
\(w=C_\downarrow^{\rm pair}/(u+D_g)\), \(a=m^{\rm in}_\uparrow-u\) and
\(b=1-m^{\rm in}_\downarrow-w\). This proves a sufficient identifiability
condition, not identifiability for every possible preparation and
survival law. The finite-data method below does not need to select this
root or to certify these gaps.

\subsubsection{S2.3 Simultaneous paired-cell
event}\label{s2.3-simultaneous-paired-cell-event}

For each direction, a fixed number \(n_r\) of independent probes is
performed. Each independently chooses one of \(J_r\) prespecified,
equally spaced phase centers with probability \(1/J_r\). The preparation
law and response table are repeatable within each phase. The phase
choices are discrete; no continuously uniform phase distribution is
assumed.

Unconditionally over phase assignment, the pooled pair outcomes are
independent and identically distributed with table
\(\bar\Pi_r=J_r^{-1}\sum_j\Pi_{rj}\). Each pooled cell count therefore
has a binomial marginal. Different cells need not be independent.

For a binomial count \(k\) out of \(n\), use the two-sided
Clopper-Pearson interval with failure allocation \(\alpha\) {[}14{]}:

\[
\begin{aligned}
\operatorname{CP}_L(k,n;\alpha)
&=\begin{cases}0,&k=0,\\
\operatorname{Beta}^{-1}_{\alpha/2}(k,n-k+1),&k>0,\end{cases}\\
\operatorname{CP}_U(k,n;\alpha)
&=\begin{cases}1,&k=n,\\
\operatorname{Beta}^{-1}_{1-\alpha/2}(k+1,n-k),&k<n.\end{cases}
\end{aligned}
\tag{S12}
\]

For \(n=0\) the interval is \([0,1]\). The construction follows by
inversion of binomial tails and has coverage at least \(1-\alpha\),
including its discrete conservatism. Allocate \(\alpha_C/8\) to each of
the eight pooled cells. The event \(E_C\) that all eight true
probabilities are included has probability at least \(1-\alpha_C\) by
the union bound.

For each direction the admissible probability table lies in

\[
\mathcal P_r=
\left\{p:\ L_i\le p_i\le U_i,\quad\sum_{i=1}^4p_i=1\right\}.
\tag{S13}
\]

It is important that the pooled binomial claim is unconditional over
independent mixture assignments. Conditioning on realized unequal phase
counts would generally produce a sum of nonidentical Bernoulli
variables, rather than a binomial variable with the same pooled
probability.

\subsubsection{S2.4 A finite contractor that preserves the true
channel}\label{s2.4-a-finite-contractor-that-preserves-the-true-channel}

For an upward observed table \(p\), its forbidden latent cell gives

\[
0=(1-a)\{(1-b)p_{10}-bp_{11}\}
-a\{(1-b)p_{00}-bp_{01}\}.
\tag{S14}
\]

Whenever the denominator is positive,

\[
a=\mathcal A(p,b)
=\frac{(1-b)p_{10}-bp_{11}}{p_{00}+p_{10}-b}.
\tag{S15}
\]

Flipping both reported bits of a downward table exchanges \(a\) and
\(b\) and converts it to an upward table, giving
\(b=\mathcal A(\widetilde p,a)\).

Initialize \(a_L=b_L=0\). Every reported-bit mean lies between \(a\) and
\(1-b\). Hence an upper bound on \(a\) is the smallest upper bound on
the four initial/terminal bit means, and an upper bound on \(b\) is the
smallest value of one minus their lower bounds. The marginal bounds here
are obtained directly over (S13).

Every vertex of (S13) has at least three coordinates at their interval
endpoints. Enumerating the free coordinate and the endpoint choices
produces at most \(4\cdot2^3=32\) candidates. The remaining coordinate
is fixed by normalization; infeasible candidates are discarded. With a
denominator positive over the whole current product region, a
linear-fractional function attains its extrema over \(\mathcal P_r\) at
vertices. For fixed \(p\), its extrema over the other channel coordinate
occur at interval endpoints. Thus evaluating the vertices and two
channel endpoints encloses the image in (S15).

Intersect the current \(a\) interval with the upward image and then the
current \(b\) interval with the flipped downward image. If denominator
positivity cannot be established over the entire product, skip that
contraction. The implementation performs 32 iterations. By induction,
each intersection preserves the true channel on \(E_C\); neither
convergence nor uniqueness is required. A contradiction or unusable
positive-contrast condition leads to an inconclusive result. The final
channel region is the rectangle \(\mathcal R=[a_L,a_U]\times[b_L,b_U]\).
It can contain channels that are not jointly feasible with any physical
table; retaining them only weakens the later certificate.

\subsection{Appendix S3. Phase calibration and a full operational
envelope}\label{s3.-phase-calibration-and-a-full-operational-envelope}

\subsubsection{S3.1 Cancellation of unknown
preparation}\label{s3.1-cancellation-of-unknown-preparation}

At each phase obtain confidence intervals for the two probabilities in (S9). For direction \(r\) and phase \(j\), condition on the realized
phase assignments and use its actual probe count. Allocate
\(\alpha_P/[2(J_\uparrow+J_\downarrow)]\) to each margin. Conditional
binomial coverage and then averaging over phase assignments give
\(P(E_P)\ge1-\alpha_P\) for the simultaneous phase-marginal event. The
paired-cell and phase-marginal events use the same observations and need
not be independent.

Write \(s_{\rm cal}=m^{\rm start}_r\), \(v_{\rm cal}=m^{\rm end}_r\), and let \(e_{\rm ro}=b\) for upward
probes or \(e_{\rm ro}=a\) for downward probes. Equation (S9) yields

\[
S=\frac{v_{\rm cal}-e_{\rm ro}}{1-s_{\rm cal}-e_{\rm ro}}.
\tag{S16}
\]

Preparation cancels because \(1-s_{\rm cal}-e_{\rm ro}=d(1-\epsilon^{\rm prep}_r)\). If the initially
mismatched preparation mass cannot be bounded away from zero, survival
need not be identifiable.

For intervals \(s_{\rm cal}\in[s_L,s_U]\), \(v_{\rm cal}\in[v_L,v_U]\), \(e_{\rm ro}\in[e_{{\rm ro},L},e_{{\rm ro},U}]\),
first require \(1-s_U-e_{{\rm ro},U}>0\). Let \([z]_{[0,1]}=\min(1,\max(0,z))\).
Then a valid enclosure is

\[
\begin{aligned}
S_L&=\min_{e_{\rm ro}\in\{e_{{\rm ro},L},e_{{\rm ro},U}\}}
\left[\frac{v_L-e_{\rm ro}}{1-s_L-e_{\rm ro}}\right]_{[0,1]},\\
S_U&=\max_{e_{\rm ro}\in\{e_{{\rm ro},L},e_{{\rm ro},U}\}}
\left[\frac{v_U-e_{\rm ro}}{1-s_U-e_{\rm ro}}\right]_{[0,1]}.
\end{aligned}
\tag{S17}
\]

The clipped ratio is nondecreasing in \(s_{\rm cal}\) and \(v_{\rm cal}\): nonpositive numerators clip to zero, and positive numerators give a nondecreasing ratio in \(s_{\rm cal}\) because the denominator is positive. Before clipping, the ratio is linear-fractional in \(e_{\rm ro}\) with positive denominator. Its extrema in
\(e_{\rm ro}\) therefore occur at endpoints. Clipping accommodates nonphysical
parts of the outer rectangle while retaining the true survival. If the
denominator condition fails, use \([S_L,S_U]=[0,1]\).

The mean hazard over the window lies in

\[
[H^L_{rj},H^U_{rj}]
=\left[-\frac{\log S_{U,rj}}{\tau},
       -\frac{\log S_{L,rj}}{\tau}\right],
\tag{S18}
\]

with upper endpoint \(+\infty\) when \(S_L=0\). Pooled survival cannot
be substituted here: with phase-varying preparation its ratio is
weighted by \(1-\epsilon^{\rm prep}_{rj}\), rather than uniformly averaging the
phase survivals.

\subsubsection{S3.2 The circular interpolation
allowance}\label{s3.2-the-circular-interpolation-allowance}

Let \(\Delta_r=T_c/J_r\), with \(J_r\ge2\) and \(\tau+\Delta_r\le T_c\).
Every operational phase is within \(\Delta_r/2\) of a calibration
center. In coordinates centered on the nearest window, the Lipschitz
discrepancy from its window mean is at most \(\mathsf L_r\) times
\(\tau^{-1}\int_{-\tau/2}^{\tau/2}|z-u|\,du\), where
\(|z|\le\Delta_r/2\). Circular distance agrees with this ordinary
distance because \(\tau+\Delta_r\le T_c\). The maximum is

\[
D_r^\phi=
\begin{cases}
\Delta_r/2,&\Delta_r\ge\tau,\\
\tau/4+\Delta_r^2/(4\tau),&\Delta_r<\tau.
\end{cases}
\tag{S19}
\]

Consequently, on \(E_C\cap E_P\),

\[
\begin{aligned}
g_{rL}&=\max\{0,\min_j H^L_{rj}-\mathsf L_rD_r^\phi\},\\
g_{rU}&=\max_j H^U_{rj}+\mathsf L_rD_r^\phi,\\
g_-&=\min_r g_{rL},\qquad g_+=\max_r g_{rU}.
\end{aligned}
\tag{S20}
\]

These bounds cover both response directions throughout the cycle and, by
the transfer assumption, throughout operation. The lower-certificate
implementation requires \(1<g_-\le g_+<\infty\) and \(1-a_U-b_U>0\);
otherwise it returns zero. Calibration failure probabilities are charged
once each for \(E_C\) and \(E_P\). Reusing the channel rectangle inside
(S17) does not require charging \(E_C\) a second time.

\subsection{Appendix S4. Conditional reset and response
bridge}\label{s4.-conditional-reset-and-response-bridge}

\subsubsection{S4.1 Mismatch and the transformed detector
population}\label{s4.1-mismatch-and-the-transformed-detector-population}

Condition throughout an execution on \(\mathcal F_{\ell-1}\). Write
\(z_\ell=E[Z\mid\mathcal F_{\ell-1}]\) and
\(\chi_\ell=P(X\ne Z\mid\mathcal F_{\ell-1})\). Choose any reference
\(g_0>1\) and define

\[
A_0=1-\frac1{g_0},\quad
\delta_g=\max\{|g_0-g_-|,|g_+-g_0|\},\quad
\beta=1+g_-.
\tag{S21}
\]

Detector evolution can be written

\[
z_\ell'=g_0(p_\ell-z_\ell)+e_\ell,\qquad
|e_\ell|\le\delta_g\chi_\ell .
\tag{S22}
\]

Indeed, the residual is the conditional mean of
\((\gamma_\uparrow-g_0)\mathbf1_{\{X=1,Z=0\}}
-(\gamma_\downarrow-g_0)\mathbf1_{\{X=0,Z=1\}}\). This remains valid for
predictable history-dependent hazards lying in the operational envelope.

Set \(\zeta_\ell=z_\ell-1/2\) and \(C_\ell=u_\ell-A_0\zeta_\ell\).
Algebra using \(u_\ell'=f-u_\ell\) gives

\[
C_\ell'=f-g_0C_\ell+r_\ell,\qquad
r_\ell=-A_0e_\ell .
\tag{S23}
\]

This is an identity for conditional populations, not a differentiation
of noisy observed data.

If \(|f|\le b_f\), physical jumps create mismatch at rate at most
\((1/2+b_f)(1-\chi_\ell)\) and remove it at rate at least
\((1/2-b_f)\chi_\ell\). Detector correction removes it at rate at least
\(g_-\chi_\ell\). Therefore

\[
\chi_\ell'\le\frac12+b_f-\beta\chi_\ell .
\tag{S24}
\]

\subsubsection{S4.2 Explicit reset
constants}\label{s4.2-explicit-reset-constants}

The logistic map is \(1/4\)-Lipschitz. During reset, define

\[
b_{\rm reset}=\min\{1/2,\epsilon_{\rm reset}/4\},\quad
m_s=\frac{1/2+b_{\rm reset}}{\beta},\quad
m_0^U=m_s+(1-m_s)e^{-\beta\rho}.
\tag{S25}
\]

Solving (S24) from the worst initial mismatch \(\chi_\ell(-\rho)\le1\)
proves \(\chi_\ell(0)\le m_0^U\). The actual physical reset map is

\[
u_\ell(0)=e^{-\rho}u_\ell(-\rho)
+\int_{-\rho}^0 e^t f_\ell^r(t)\,dt,
\tag{S26}
\]

where \(f_\ell^r\) is the conditional mean reset forcing if reset
control is history-dependent. Thus
\(|u_\ell(0)|\le e^{-\rho}/2+b_{\rm reset}(1-e^{-\rho})\), which is generally
nonzero.

At reset entry, \(|C_\ell|\le(1+A_0)/2=1-1/(2g_0)\). Integrating (S23),
using (S24), gives the sharper transformed reset bound

\[
\begin{aligned}
I_r&=\frac{m_s}{g_0}(1-e^{-g_0\rho})
+(1-m_s)\frac{e^{-\beta\rho}-e^{-g_0\rho}}{g_0-\beta},\\
C_r&=\left(1-\frac1{2g_0}\right)e^{-g_0\rho}
+\frac{b_{\rm reset}}{g_0}(1-e^{-g_0\rho})+A_0\delta_g I_r,\\
|C_\ell(0)|&\le C_r.
\end{aligned}
\tag{S27}
\]

At \(g_0=\beta\), the quotient in \(I_r\) is interpreted as
\(\rho e^{-g_0\rho}\). The integral defining \(I_r\) is nonnegative.
This reset allowance retains arbitrary pre-reset memory rather than
asserting complete preparation.

\subsubsection{S4.3 Fine-cell forcing and its
correlations}\label{s4.3-fine-cell-forcing-and-its-correlations}

For \(t\in[0,h_0]\), absolute continuity and (S2) allow integration of the slope bound from either endpoint. Thus \(|x(s_{i-1}+t)|\le\epsilon_x+K\min(t,h_0-t)\). The logistic function has derivative magnitude at most \(1/4\), giving

\[
|f(s_{i-1}+t)|\le
\frac{\epsilon_x}{4}+\frac K4\min(t,h_0-t).
\tag{S28}
\]

For mismatch control use

\[
b_p=\min\{1/2,\epsilon_x/4+Kh_0/8\},\quad
\bar m=\max\{m_0^U,(1/2+b_p)/\beta\},\quad
A_{\rm rsp}=A_0\delta_g\bar m.
\tag{S29}
\]

Equation (S24) implies \(\chi_\ell(s)\le\bar m\) on the main interval,
so \(|r_\ell(s)|\le A_{\rm rsp}\). Let \(w_\ell\) solve
\(w_\ell'=f+r_\ell-g_0w_\ell\), \(w_\ell(0)=0\). Then
\(C_\ell(s)=C_\ell(0)e^{-g_0s}+w_\ell(s)\). At the fine nodes,

\[
\begin{aligned}
w_{\ell,i}&=r_g w_{\ell,i-1}+\omega_{\ell i},
\qquad r_g=e^{-g_0h_0},\\
|\omega_{\ell i}|&\le J,\\
J&=\frac{\epsilon_x/4+A_{\rm rsp}}{g_0}(1-e^{-g_0h_0})
+\frac{K}{4g_0^2}(1-e^{-g_0h_0/2})^2.
\end{aligned}
\tag{S30}
\]

The triangular forcing term follows from
\(\int_0^{h_0}e^{-g_0(h_0-t)}\min(t,h_0-t)\,dt
=(1-e^{-g_0h_0/2})^2/g_0^2\). Increments of \(w\) satisfy
\(\Delta w_\ell=F\omega_\ell\), where

\[
F_{ij}=
\begin{cases}
1,&i=j,\\
-(1-r_g)r_g^{i-j-1},&i>j,\\
0,&i<j.
\end{cases}
\tag{S31}
\]

Thus the fine-cell forcing enters through one common vector
\(\omega_\ell\). Replacing it with independent coordinate allowances
after every projection would discard this structure.

\subsubsection{S4.4 Exact standardized increment
identity}\label{s4.4-exact-standardized-increment-identity}

Define the fine physical increments and vectors

\[
\begin{aligned}
\mu_i^*&=p^*(s_i)-p^*(s_{i-1}),\\
c_i&=e^{-s_{i-1}}-e^{-s_i},\\
d_{g,i}&=e^{-g_0s_{i-1}}-e^{-g_0s_i},\qquad v=c-d_g .
\end{aligned}
\tag{S32}
\]

For a latent detector record put \(T_{\ell i}^Z=Z_{\ell,i}-Z_{\ell,i-1}
+c_i(Z_{\ell,0}-1/2)\). Combining (S4), \(u_\ell=A_0\zeta_\ell+C_\ell\)
and (S30)--(S32) yields

\[
\mu^*=A_0E[T_\ell^Z\mid\mathcal F_{\ell-1}]
+F\omega_\ell+vC_\ell(0).
\tag{S33}
\]

To verify the reset coefficient, the standardization term contributes
\(c_iC_\ell(0)\) and the decay of \(C_\ell\) contributes
\(-d_{g,i}C_\ell(0)\). Their sum is \(v_iC_\ell(0)\).

Averaging (S33) over any fixed \(M\) executions preserves the same
\(\mu^*\) and gives \(|M^{-1}\sum_\ell\omega_{\ell i}|\le J\) and
\(|M^{-1}\sum_\ell C_\ell(0)|\le C_r\). Write
\(\bar\theta^Z=M^{-1}\sum_\ell E[T_\ell^Z\mid\mathcal F_{\ell-1}]\) for
the averaged conditional latent contrast. These are deterministic bounds
on conditional quantities. Neither trial independence nor stationary
initialization is used.

\subsection{Appendix S5. A main-data event that permits
carryover}\label{s5.-a-main-data-event-that-permits-carryover}

\subsubsection{S5.1 Native contrasts and raw
squares}\label{s5.1-native-contrasts-and-raw-squares}

Retain nodes \(\mathcal I=\{i_0=0<i_1<\cdots<i_m=N\}\). For a retained
adjacent pair \(u<w\) define

\[
\begin{aligned}
c_{uw}&=e^{-s_u}-e^{-s_w},\\
T_{\ell,uw}&=Y_{\ell,w}-Y_{\ell,u}
+c_{uw}(Y_{\ell,0}-1/2),\\
\bar T_{uw}&=\frac1M\sum_{\ell=1}^M T_{\ell,uw},\qquad
V_{uw}=\sum_{\ell=1}^M T_{\ell,uw}^2.
\end{aligned}
\tag{S34}
\]

The deterministic bound \(|T_{\ell,uw}|\le b_{uw}=1+c_{uw}/2\) is
sufficient below. Include the direct endpoint statistic \(T_{\ell,0N}\)
in the same event. There are \(D=m+1\) distinct statistics when \(m>1\)
and \(D=1\) for endpoint-only observations; the duplicated endpoint is
counted once.

Let \(\theta_{\ell j}=E[T_{\ell j}\mid\mathcal F_{\ell-1}]\) and
\(\bar\theta_j=M^{-1}\sum_\ell\theta_{\ell j}\). This conditional mean
may depend on previous trials, including the joint state carried into
reset.

\subsubsection{S5.2 Raw-square exponential
inequality}\label{s5.2-raw-square-exponential-inequality}

For \(\xi\ge-1\) and \(0\le\lambda<1\), the proof of Lemma 4.1 by Fan, Grama and Liu [15, Eq. (4.12)] gives the pointwise inequality

\[
\exp\{\lambda\xi-\psi(\lambda)\xi^2\}\le1+\lambda\xi,
\qquad
\psi(\lambda)=-\log(1-\lambda)-\lambda.
\tag{S35}
\]

Apply it to \(\xi=\pm T_{\ell j}/b_j\), which lies in \([-1,1]\). After
conditional expectation and centering its linear term,

\[
E\!\left[
e^{\lambda(\xi-E[\xi\mid\mathcal F_{\ell-1}])
-\psi(\lambda)\xi^2}
\mid\mathcal F_{\ell-1}\right]
\le e^{-\lambda E[\xi\mid\mathcal F_{\ell-1}]}
(1+\lambda E[\xi\mid\mathcal F_{\ell-1}])\le1 .
\tag{S36}
\]

The product is a nonnegative supermartingale. Markov\textquotesingle s
inequality at fixed \(M\), followed by a union bound over \(D\)
coordinates, two signs and a fixed finite grid \(\Lambda\subset(0,1)\),
proves an event \(E_D\) with \(P(E_D)\ge1-\alpha_D\) on which

\[
|\bar T_j-\bar\theta_j|\le r_j,\qquad
r_j=\min_{\lambda\in\Lambda}
\frac{\psi(\lambda)V_j/b_j+
b_j\log(2D|\Lambda|/\alpha_D)}{\lambda M}.
\tag{S37}
\]

This derivation applies the pointwise inequality to the uncentered
bounded statistic and separately subtracts its predictable mean. It does
not assume that \(T_{\ell j}\) itself has mean zero. The observed
squares are raw squares, not a fitted variance. Coordinates and
successive main executions may be dependent. The stated result uses
fixed sample sizes and makes no optional-stopping claim.

\subsection{Appendix S6. Sparse observation, the increment region and its
support}\label{s6.-sparse-observation-the-increment-region-and-its-support}

\subsubsection{S6.1 Physical projection and statistical
acquisition}\label{s6.1-physical-projection-and-statistical-acquisition}

Let \(P\in\mathbb R^{m\times N}\) have \(P_{ji}=1\) when fine interval
\(i\) is inside retained interval \(j\), and zero otherwise. Put
\(h_j=(i_j-i_{j-1})h_0\) and \(\nu^*=P\mu^*\). Summing (S33) over each
group projects \(c,F,v\) to \(Pc,PF,Pv\). The original fine \(J,C_r,N\)
remain unchanged.

Per execution, \(T_{\ell,uw}\) equals the sum of the intervening fine
contrasts, but

\[
T_{\ell,uw}^2
=\sum_{i=u+1}^w T_{\ell i}^2
+2\sum_{u<i<k\le w}T_{\ell i}T_{\ell k}.
\tag{S38}
\]

Consequently, adding fine raw-square sums does not recover the native
sparse square. Each retained-pair \(V_{uw}\) in (S34) must be
accumulated directly, or reconstructed from full per-record values
including all cross terms. The implementation stores direct sums and
squares for all ten pairs of five potential readings and selects only
the declared pairs for inference. Under the no-backaction and
conditionally independent readout model, this produces the same
retained-data law as collecting only those readings.

The reporting relation is \(\bar\theta^Y=d\bar\theta^Z+oPc\). Combining
this relation, (S33) and \(E_D\) gives, on \(E_C\cap E_P\cap E_D\),

\[
\begin{aligned}
\nu^*\in\mathcal C_{\mathcal I}
=\bigcup_{(a,b)\in\mathcal R}
\bigg\{&
\frac{A_0}{1-a-b}
\left(\bar T-\frac{a-b}{2}Pc+[-r,r]\right)\\
&+PF[-J,J]^N+Pv[-C_r,C_r]\bigg\}.
\end{aligned}
\tag{S39}
\]

The same channel applies to all coordinates. The Cartesian nuisance
bounds may retain combinations that no physical history realizes. Such
relaxation is conservative and is one source of lost precision.

\subsubsection{S6.2 Explicit lower
support}\label{s6.2-explicit-lower-support}

For \(y\in\mathbb R^m\), define the lower support
\(\ell(y)=\inf_{\nu\in\mathcal C_{\mathcal I}}y^\mathsf T\nu\). Box
support and a linear-fractional corner calculation give

\[
\begin{aligned}
\ell(y)={}&\min_{(a,b)\in\operatorname{corners}(\mathcal R)}
\frac{A_0}{1-a-b}
\left[y^\mathsf T\bar T-\frac{a-b}{2}y^\mathsf TPc
-\sum_j|y_j|r_j\right]\\
&-J\|F^\mathsf TP^\mathsf Ty\|_1
-C_r|v^\mathsf TP^\mathsf Ty|.
\end{aligned}
\tag{S40}
\]

To justify the channel step, fix either coordinate of the rectangle. The
derivative of a linear-fractional expression with positive denominator
has constant sign in the other coordinate, or is zero throughout. Its
extrema therefore occur at endpoints, and then at the four rectangle
corners. No point estimate of \(a,b\) is substituted, and no independent
channel is assigned to each physical increment.

\subsubsection{S6.3 Direct endpoint certificate on the original control
grid}\label{s6.3-direct-endpoint-certificate-on-the-original-control-grid}

The same event includes a scalar endpoint region obtained from (S39)
using the native \((\bar T_{0N},r_{0N})\),
\(P_{\rm end}=\mathbf1^\mathsf T\) and \(h=R\). Its forcing/reset
allowance is

\[
\Phi_{\rm end}
=J\|F^\mathsf T\mathbf1\|_1+C_r|\mathbf1^\mathsf Tv|
=J\frac{1-r_g^N}{1-r_g}
+C_r|e^{-g_0R}-e^{-R}|.
\tag{S41}
\]

The scalar lower support is

\[
\ell_{\rm end}(z)=
\min_{(a,b)\in\operatorname{corners}(\mathcal R)}
\frac{A_0}{1-a-b}
\left[z\bar T_{0N}-\frac{a-b}{2}z(1-e^{-R})
-|z|r_{0N}\right]-|z|\Phi_{\rm end}.
\tag{S42}
\]

This uses the original \(N\) control cells, not a fictitious one-cell
control protocol. The lower-bound formulas in S7 apply with \(m=1\) and
\(h_1=R\). Endpoint and retained-interval witnesses share the same three
primitive events.

\subsection{Appendix S7. Thermodynamic witnesses and the joint coverage
theorem}\label{s7.-thermodynamic-witnesses-and-the-joint-coverage-theorem}

\subsubsection{S7.1 Motion bounds and the heat
correction}\label{s7.1-motion-bounds-and-the-heat-correction}

For the population equation (S1), the instantaneous entropy production
is

\[
\sigma=(q-p)
\{\operatorname{logit}q-\operatorname{logit}p\}
\ge4(q-p)^2=4(p')^2 .
\tag{S43}
\]

The inequality follows because the derivative of the logit is
\(1/[p(1-p)]\ge4\). The control is bounded and \(p^*(0)=1/2\), so the
required populations are interior. The identity also follows directly by
adding \(H'(p)p'\) to the heat rate \(-xp'\), since
\(\operatorname{logit}q=-x\). This is a binary motion-dissipation bound
related to the broader stochastic speed-limit literature {[}2{]}.

Cauchy-Schwarz on each retained interval gives

\[
\begin{aligned}
\Sigma^*&\ge4\sum_{j=1}^m\frac{(\nu_j^*)^2}{h_j},\\
Q^*&\ge4\sum_{j=1}^m\frac{(\nu_j^*)^2}{h_j}
+\varphi(\mathbf1^\mathsf T\nu^*),\\
\varphi(t)&=\log2-H(1/2+t).
\end{aligned}
\tag{S44}
\]

Heat and entropy production are distinct targets. The last term is
nonnegative because of the standardized initial state, and it vanishes
at exact population closure. Closure is not assumed by inference.

\subsubsection{S7.2 Every finite witness is
valid}\label{s7.2-every-finite-witness-is-valid}

Completing the square yields, for \(h>0\), \(4u^2/h\ge yu-hy^2/16\). The
binary entropy conjugate is

\[
\varphi(t)=\sup_{\kappa\in\mathbb R}
\{\kappa t-\log\cosh(\kappa/2)\},
\qquad -1/2\le t\le1/2.
\tag{S45}
\]

For interior \(t\), differentiating the objective gives
\(t=\tfrac12\tanh(\kappa/2)\); substitution proves (S45), with boundary
values obtained by limits.

For every finite \(y,\kappa\), define

\[
\begin{aligned}
W_\Sigma(y)&=\ell(y)-\frac1{16}\sum_jh_jy_j^2,\\
W_Q(y,\kappa)&=\ell(y+\kappa\mathbf1)
-\frac1{16}\sum_jh_jy_j^2-\log\cosh(\kappa/2).
\end{aligned}
\tag{S46}
\]

On \(\nu^*\in\mathcal C_{\mathcal I}\), (S44)--(S46) give
\(W_\Sigma(y)\le\Sigma^*\) and \(W_Q(y,\kappa)\le Q^*\). No entropy is
evaluated at an unphysical point of the relaxed region: the entropy
inequality is applied only to the true increment vector, and an affine
function is then minimized over the larger region.

\textbf{Theorem S1 (joint finite-data certification).} Assume S1--S3 and
the fixed acquisition design of S5. Let any finite, measurable witnesses
\(\widehat y_\Sigma,\widehat y_Q,\widehat\kappa\) be selected from all
observed data. For usable calibration report

\[
\begin{aligned}
L_\Sigma&=\max\{0,W_\Sigma(\widehat y_\Sigma)\},\\
L_Q&=\max\{L_\Sigma,W_Q(\widehat y_Q,\widehat\kappa)\}.
\end{aligned}
\tag{S47}
\]

For unusable essential calibration or unevaluable finite witnesses
report zero, retaining the dataset. In exact arithmetic,

\[
P\{L_\Sigma\le\Sigma^*,\ L_Q\le Q^*\}
\ge1-\alpha_C-\alpha_P-\alpha_D .
\tag{S48}
\]

\textbf{Proof.} The three primitive events have the coverage established
in S2, S3 and S5. On their intersection the true channel and operational
envelope are enclosed and (S39) holds. The deterministic inequalities in
S7.2 are valid simultaneously for every finite witness, including
witnesses chosen after seeing the data. Since \(Q^*\ge\Sigma^*\ge0\),
the maximum and zero fallbacks in (S47) preserve validity. A union bound
proves (S48). \(\square\)

All deterministic identities and bounds in S4 hold simultaneously for each numerical reference \(g_0>1\) on the same primitive events. In particular, the calibration midpoint can be inserted after seeing the calibration data; this requires no additional probability allocation because the main-data statistics and their event do not depend on \(g_0\). The theorem does not charge additional probability for contractor
iterations, corner enumeration, selecting a witness, or comparing
several valid witness values. Its event can also support the endpoint
witness in S6.3. It does not automatically supply simultaneous coverage
across multiple schedules selected using the same confirmation data.
Fixing a schedule using independent exploration makes the theorem
applicable conditional on that selection.

\subsection{Appendix S8. Computing witnesses and handling
failures}\label{s8.-computing-witnesses-and-handling-failures}

\subsubsection{S8.1 A proposal problem with an explicit certificate
afterward}\label{s8.1-a-proposal-problem-with-an-explicit-certificate-afterward}

Optimization is used to find useful directions, not to prove a lower
bound by reporting a solver\textquotesingle s approximate primal
minimum. One convenient representation uses \(\lambda_c=1/(1-a-b)\) and
\(\vartheta_c=(a-b)/[2(1-a-b)]\). Let \(\delta\) be the main-data error and
set \(e_c=\lambda_c\delta\). Then

\[
\nu=A_0(\lambda_c\bar T-\vartheta_cPc+e_c)
+PF\omega+PvC
\tag{S49}
\]

is linear in its new variables. The transformed channel constraints are

\[
\begin{aligned}
\tfrac12+(a_L-\tfrac12)\lambda_c
&\le\vartheta_c\le\tfrac12+(a_U-\tfrac12)\lambda_c,\\
-\tfrac12-(b_U-\tfrac12)\lambda_c
&\le\vartheta_c\le-\tfrac12-(b_L-\tfrac12)\lambda_c,
\end{aligned}
\tag{S50}
\]

along with \(1/(1-a_L-b_L)\le\lambda_c\le1/(1-a_U-b_U)\),
\(|e_{c,j}|\le r_j\lambda_c\), \(|\omega_i|\le J\) and \(|C|\le C_r\).
Thus minimizing \(4\sum_j\nu_j^2/h_j\) is a convex quadratic proposal
problem over linear constraints. An approximate minimizer
\(\widehat\nu\) suggests \(y_j=8\widehat\nu_j/h_j\). Regardless of
convergence or primal feasibility, any resulting finite \(y\) is a valid
witness once reevaluated by (S40) and (S46).

The implementation also tries zero and a coordinate-based direction. For
the latter, compute coordinate outer intervals
\([\ell(e_j),-\ell(-e_j)]\), choose each interval\textquotesingle s
point nearest zero, and multiply it by \(8/h_j\). For heat, bounded
scalar searches over \(\kappa\in[-16,16]\) propose candidates for the
selected entropy direction and for \(y=0\), while retaining
\(\kappa=0\). The explicit heat witness determines the reported value.
Limiting the scalar search changes possible sharpness, not validity.

\subsubsection{S8.2 Probability, numerical arithmetic and failure
semantics}\label{s8.2-probability-numerical-arithmetic-and-failure-semantics}

The implemented allocation is \(\alpha_D=0.03\), \(\alpha_C=0.005\),
\(\alpha_P=0.015\), giving at least 95\% joint analytical coverage. The
fixed grid is \(\Lambda=\{0.01,0.02,0.05,0.1,0.2,0.4,0.7\}\). Invalid contrast
or response calibration produces zero lower bounds. Solver exceptions
and nonconvergence do not remove observations; finite proposals are
checked by the same support formula and zero remains available.
Malformed externally supplied arrays are input errors rather than
successful certificates.

The guarantee is an exact-arithmetic statement about a finite-sample
construction and conservative enclosures. True population probabilities
are not inference inputs. Floating-point evaluation introduces a
separate numerical question. The supplied code uses outward rounding in
parts of the cell contractor and subtracts a \(10^{-12}\) guard before
flooring positive lower outputs to a \(10^{-12}\) grid. The
beta-quantile implementation, elementary transcendental functions and
all intermediate operations are not supplied as a complete certified
interval-arithmetic system.

Independent support, high-precision and replay checks validate the
evaluated instances and the correspondence of code to formulas. They are
not a proof of numerical enclosure for every conceivable input. Neither
successful numerical checks nor observed Monte Carlo coverage replaces
the conditional model guarantee in (S48).

\subsection{Appendix S9. Why physical endpoints can conceal
dissipation}\label{s9.-why-physical-endpoints-can-conceal-dissipation}

The physical transition kernel between 0 and \(R\) has the form

\[
p(R)=e^{-R}p(0)+I,\qquad
I=\int_0^R e^{-(R-s)}q(x(s))\,ds.
\tag{S51}
\]

If the standardized protocol closes, \(p^*(0)=p^*(R)=1/2\), then
\(I=(1-e^{-R})/2\). The entire ideal physical endpoint kernel is
consequently

\[
K_{0R}=\frac12
\begin{pmatrix}
1+e^{-R}&1-e^{-R}\\
1-e^{-R}&1+e^{-R}
\end{pmatrix}.
\tag{S52}
\]

It equals the kernel for the equilibrium protocol \(x\equiv0\). Under
the same initial physical law, the joint law of \((X_0,X_R)\) is
therefore identical for these protocols. Any nonconstant standardized
trajectory has positive entropy production by (S43), even when its
endpoints close. Increasing only the number of such ideal physical
endpoint records cannot generally distinguish this closed dissipation
from equilibrium.

This statement is deliberately about ideal physical endpoint records. A
delayed detector\textquotesingle s terminal state can retain path
information, so (S52) does not assert equality of the actual joint law
of \((Y_0,Y_R)\). The endpoint lower certificate in S6.3 may be
inconclusive for the simulated data without proving that every possible
analysis of delayed endpoint records must fail.

\subsection{Appendix S10. Bounded detector departures and sufficient detection}\label{app:departures}
Appendices S1--S9 establish the basic zero-departure result. We now assume a known nonnegative upper departure intensity \(\eta\) when the detector matches the physical state. The corrective rates under the clamped input remain repeatable functions of phase with the specified regularity, the resulting envelope transfers to reset and driving, and the common reporting channel is conditionally independent with no backaction. Calibration probes are mutually independent, with independent phase assignments drawn uniformly as in S2 and S3. Conditional on the direction and phase, the complete distribution of each probe, including its matched-state departure law, is repeatable across probes. Thus the pooled actual-cell counts and phase-conditional actual margins retain their binomial laws; the Clopper--Pearson events are valid. A rate bound alone does not establish this sampling condition. Main executions may remain dependent. We use the same three simultaneous confidence events on the actual observations.

\subsubsection{S10.1 Calibration in the presence of bounded departures}
Under a known clamped physical input, couple the actual detector to a shadow detector with the same initial state and the same corrective intensity, but no departures from the matched state. Common corrective clocks preserve $Z_{\rm actual}\le Z_{\rm shadow}$ for the up clamp and the reverse order for the down clamp. Couple the initial report identically and the final reports using a common independent uniform variate. Because $d>0$, the order is preserved by the reporting channel. The shadow latent paired table is triangular, so the forbidden-cell identities (5) and Appendix S2 apply to it, even if the actual table is not triangular.

Let $D_Z(t)$ be the probability that the two latent detector states differ, conditional on phase and initial report. Given the initial detector state and phase, the reporting step does not alter the subsequent clamp dynamics; the stated intensity bounds therefore hold under this conditioning. The initial difference is zero. When the states coincide, a departure can create a difference at intensity at most $\eta$. When they differ, the actual detector is mismatched and a correction removes the difference. If a valid lower bound $g_L\ge0$ is available throughout the probe window, comparison for the scalar differential inequality gives
\begin{equation}
 D_Z'(t)\le \eta-(\eta+g_L)D_Z(t),\qquad
 D_Z(\tau)\le d_\eta(g_L)=\frac{\eta}{\eta+g_L}(1-e^{-(\eta+g_L)\tau}).
 \label{eq:recovery}
\tag{S53}
\end{equation}
Since $d_\eta(g_L)=\eta\int_0^\tau e^{-(\eta+g_L)t}\,dt$, it is nonincreasing in $g_L$ (strictly decreasing for positive $\eta$ and $\tau$). At $\eta=0$ define the bound to be zero, including the case $g_L=0$. With $g_L=0$, this is $1-e^{-\eta\tau}$. The same bound controls the final reporting discrepancy. In particular, even when $Z_0$ is unknown, the difference is bounded uniformly conditional on the initial report. For row $i$ of a reported paired table, each cell changes by at most $\Pr(Y_0=i)d_\eta(g_L)$. This remains true for the uniform phase mixture if a common $g_L$ covers the entire cycle.

Let $[l_{ij},u_{ij}]$ be simultaneous confidence intervals for the \emph{actual} pooled cells, and $j_{\rm err}$ denote the terminal bit that differs from the input (0 for the up clamp, 1 for down). Set $u^{\rm row}_i=\min(1,\sum_j u_{ij})$. The shadow cells are enclosed by
\begin{align}
 [l^0_{i,j_{\rm err}},u^0_{i,j_{\rm err}}]&=[\max(0,l_{i,j_{\rm err}}-u^{\rm row}_i d_\eta),u_{i,j_{\rm err}}],\tag{S54}\\
 [l^0_{i,1-j_{\rm err}},u^0_{i,1-j_{\rm err}}]&=[l_{i,1-j_{\rm err}},\min(1,u_{i,1-j_{\rm err}}+u^{\rm row}_i d_\eta)].\tag{S55}
\end{align}
The first-stage implementation may replace $u^{\rm row}_i$ by one for a simpler valid enlargement. Intersect with normalization, then apply the interval-tightening procedure in Appendix S2.4. The true channel remains in the resulting outer rectangle on the pooled-cell event. For each phase, let $s_{\rm cal}$ be the probability that the initial report equals the clamped physical input (the opposite of the intended initial detector state), and $v_{\rm cal}$ the probability that the terminal report differs from the clamped input. These are the probabilities in (6) and (S9). The shadow has the same $s_{\rm cal}$; if the actual $v_{\rm cal}$ interval is $[v_L,v_U]$, the shadow terminal mismatch probability $v^0$ lies in $[\max(0,v_L-d_\eta),v_U]$. Apply the survival ratio
\begin{equation}
 S=(v^0-e_{\rm ro})/(1-s_{\rm cal}-e_{\rm ro}),\quad e_{\rm ro}=b\ \text{(up)},\quad e_{\rm ro}=a\ \text{(down)},
\tag{S56}
\end{equation}
and propagate the interval via $-\log S/\tau$ and the circular Lipschitz allowance. As before, a nonpositive denominator leads to an uninformative survival interval, and unusable calibration yields zero certificates.

\textbf{Recovery refinement.} Start from $d_\eta(0)$, compute the channel and corrective-rate envelope using the widened intervals, and use its lower endpoint as $g_L$ in Eq.~\eqref{eq:recovery}. The implementation uses three calibration passes: an initial pass with $g_L=0$, followed by two passes using the smaller of the previous valid discrepancy allowance and the bound from Eq.~\eqref{eq:recovery} evaluated at the previous valid lower rate. An unusable intermediate result can be assigned the trivial lower rate zero; the final unusable result returns zero certificates. On the original pooled-cell and phase-marginal events, the shadow table and rates are retained at every iteration by induction. Each iteration uses the original actual-cell and actual-margin intervals; no new empirical event is required. The fixed number of passes does not require convergence. This procedure assumes corrective phase repeatability and transfer, not the absence of matched-state departures. The true departure bound is neither estimated nor made valid by this refinement.

\subsubsection{S10.2 Response and reset bridge}
Condition on all history before a main execution and suppress its execution index. Write $z=E[Z\mid\mathcal F]$, $p=E[X\mid\mathcal F]$, and $\chi=\Pr(X\ne Z\mid\mathcal F)$. Choose any $g_0>1$, $A_0=1-1/g_0$, $\delta_g=\max(|g_0-g_-|,|g_+-g_0|)$, and $\beta=1+g_-$. The physical marginal is unchanged. The conditional detector equation and mismatch inequality become
\begin{align}
 z'&=g_0(p-z)+e_{\rm dyn},\quad |e_{\rm dyn}|\le \delta_g\chi+\eta(1-\chi)\le\delta_g\chi+\eta,\tag{S57}\\
 \chi'&\le \tfrac12+b_f-\beta\chi+\eta(1-\chi)\le\tfrac12+b_f-\beta\chi+\eta,\tag{S58}
\end{align}
where $|q(x)-1/2|\le b_f$. In the reset and main stages, solve the last inequality by comparison with the zero-departure envelope of Appendix S4. With initial mismatch at most one, the additional forcing $\eta$ raises that envelope by at most $\eta/\beta$ throughout reset and main, including the boundary between them. This statement uses the original piecewise constant bounds on $b_f$; it does not assume independent cycles.

The transformed conditional population $C=p-1/2-A_0(z-1/2)$ still obeys $C'=f-g_0 C-A_0 e_{\rm dyn}$, with $f=q(x)-1/2$. Relative to the original bound on the transformed forcing, it suffices to add the constant
\begin{equation}
 E_\eta=A_0\eta(1+\delta_g/\beta).
\tag{S59}
\end{equation}
The exponential convolution on each fine cell of length $h_0$ and on reset gives the replacements
\begin{equation}
 J_\eta=J+\frac{E_\eta}{g_0}(1-e^{-g_0h_0}),\qquad
 C_{r,\eta}=C_r+\frac{E_\eta}{g_0}(1-e^{-g_0\rho}).
 \label{eq:allowance}
\tag{S60}
\end{equation}
Here $J,C_r$ are exactly the original zero-departure constants of Appendix S4 evaluated at the newly calibrated corrective-rate envelope. The matrices $F,P$, the vector $v=c-d_g$, and the conditional bridge identity are unchanged. In particular, with $T^Z_{\ell i}=Z_{\ell i}-Z_{\ell,i-1}+c_i(Z_{\ell,0}-1/2)$, it gives
\begin{equation}
 \mu^*=A_0 E[T^Z_\ell\mid\mathcal F_{\ell-1}]+F\omega_\ell+v C_\ell(0),\qquad
 |\omega_{\ell i}|\le J_\eta,\quad |C_\ell(0)|\le C_{r,\eta}.
\tag{S61}
\end{equation}
The main reported statistics, their bounded-observation martingale event, and readout correction are unchanged. Substitute Eq.~\eqref{eq:allowance} in the original joint support formula and use the same explicitly evaluated finite witnesses for heat and entropy. On the pooled-cell, phase-marginal and main-data events, each of which concerns actual observations, the shadow calibration and the modified bridge hold simultaneously. The union bound therefore retains $1-\alpha_C-\alpha_P-\alpha_D=0.95$ simultaneous lower coverage in exact arithmetic. Any data-selected finite $g_0>1$, including the calibrated envelope midpoint, is valid since the deterministic argument holds for every such value on that event. This extension does not cover dependent readout errors, unknown clock error or unqualified departure bounds.

\subsubsection{S10.3 Explicit sufficient detection condition}
For a retained increment vector, let $\ell_\eta(y)$ be the lower support of its joint confidence set using Eq.~\eqref{eq:allowance}. The entropy witness has value $\ell_\eta(y)-\sum_j h_j y_j^2/16$. Fix any nonzero direction $u$ and write $H_u=\sum_j h_j u_j^2$. Positive homogeneity of lower support for nonnegative scalars gives a closed-form witness $y=t u$, $t=8[\ell_\eta(u)]_+/H_u$. Including this witness in the candidate set supplies the valid certificate
\begin{equation}
 L_\Sigma^{(u)}=\frac{4[\ell_\eta(u)]_+^2}{H_u},\qquad Q^*\ge\Sigma^*\ge L_\Sigma^{(u)}.
\tag{S62}
\end{equation}
It suffices to have $\ell_\eta(u)>0$ for positive certification, or $\ell_\eta(u)\ge\sqrt{L_*H_u}/2$ for a specified positive target $L_*$.

A conditional Hoeffding comparison provides an explicit sufficient count. Let $u=\pm\mathbf e_j$ and $\bar\theta_j$ be the average conditional mean of the main statistic. Define $S_{\rm sig}$ as a valid lower bound, uniform over permissible histories on the calibration event, for the support expression with $\bar\theta_j$ in place of the empirical mean and zero main-data radius (including the forcing and reset deductions). Let $d_{\min}=1-a_U-b_U>0$, $b_j=1+\tilde c_j/2$ with $\tilde c_j=(Pc)_j$, and $D$ the declared number of scalar statistics. The simultaneous conditional Hoeffding event uses radius $r_j=b_j\sqrt{2\log(2D/\alpha_D)/M}$. On it, the empirical support with radius deduction satisfies $\ell_\eta(u)\ge S_{\rm sig}-2A_0r_j/d_{\min}$. Thus for $\Delta=S_{\rm sig}-\sqrt{h_j L_*}/2>0$, a sufficient count is
\begin{equation}
 M\ge\frac{8A_0^2 b_j^2\log(2D/\alpha_D)}{d_{\min}^2\Delta^2}.
\tag{S63}
\end{equation}
If calibration is random, a design-level count must use bounds on these quantities valid over the declared calibration outcomes; it cannot select the fixed acquisition count after examining main data. The count is sufficient for this specific confidence construction and input margin; the structural deductions remain even as $M$ grows.

\subsection{References}\label{references}
\small

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  U. Seifert, \emph{Entropy Production along a Stochastic Trajectory and
  an Integral Fluctuation Theorem}, Physical Review Letters \textbf{95},
  040602 (2005). DOI:
  \href{https://doi.org/10.1103/PhysRevLett.95.040602}{\nolinkurl{10.1103/PhysRevLett.95.040602}}.
\item
  N. Shiraishi, K. Funo and K. Saito, \emph{Speed Limit for Classical
  Stochastic Processes}, Physical Review Letters \textbf{121}, 070601
  (2018). DOI:
  \href{https://doi.org/10.1103/PhysRevLett.121.070601}{\nolinkurl{10.1103/PhysRevLett.121.070601}}.
\item
  P. Singh and K. Proesmans, \emph{Inferring entropy production from
  time-dependent moments}, Communications Physics \textbf{7}, 231
  (2024). DOI:
  \href{https://doi.org/10.1038/s42005-024-01725-3}{\nolinkurl{10.1038/s42005-024-01725-3}}.
\item
  S. Otsubo, S. K. Manikandan, T. Sagawa and S. Krishnamurthy,
  \emph{Estimating time-dependent entropy production from
  non-equilibrium trajectories}, Communications Physics \textbf{5}, 11
  (2022). DOI:
  \href{https://doi.org/10.1038/s42005-021-00787-x}{\nolinkurl{10.1038/s42005-021-00787-x}}.
\item
  P. E. Harunari, C. E. Fiore and A. C. Barato, \emph{Inference of
  entropy production for periodically driven systems}, Physical Review E
  \textbf{110}, 064126 (2024). DOI:
  \href{https://doi.org/10.1103/PhysRevE.110.064126}{\nolinkurl{10.1103/PhysRevE.110.064126}}.
\item
  R. Bebon and A. Godec, \emph{Thermodynamic Concentration Inequalities:
  Controlling Uncertainty in Finite-Time and Small-Sample Thermodynamic
  Inference}, \href{https://arxiv.org/abs/2609.04162}{arXiv:2609.04162} (2026), preprint.
\item
  D. J. Skinner and J. Dunkel, \emph{Estimating Entropy Production from
  Waiting Time Distributions}, Physical Review Letters \textbf{127},
  198101 (2021). DOI:
  \href{https://doi.org/10.1103/PhysRevLett.127.198101}{\nolinkurl{10.1103/PhysRevLett.127.198101}}.
\item
  J. H. Fritz, B. Ertel and U. Seifert, \emph{Entropy estimation for
  partially accessible Markov networks based on imperfect observations:
  Role of finite resolution and finite statistics}, Physical Review E
  \textbf{111}, 044106 (2025). DOI:
  \href{https://doi.org/10.1103/PhysRevE.111.044106}{\nolinkurl{10.1103/PhysRevE.111.044106}}.
\item
  T. R. Gingrich, O. A. Igoshin, A. B. Kolomeisky and D. E. Makarov,
  \emph{Thermodynamic inference from noisy single-molecule time series},
  Journal of Chemical Physics \textbf{165}, 124124 (2026). DOI:
  \href{https://doi.org/10.1063/5.0354355}{\nolinkurl{10.1063/5.0354355}}.
\item
  K. Blom, K. Song, E. Vouga, A. Godec and D. E. Makarov,
  \emph{Milestoning estimators of dissipation in systems observed at a
  coarse resolution}, Proceedings of the National Academy of Sciences
  \textbf{121}, e2318333121 (2024). DOI:
  \href{https://doi.org/10.1073/pnas.2318333121}{\nolinkurl{10.1073/pnas.2318333121}}.
\item
  A. M. Maier, B. Häsler and U. Seifert, \emph{Compensating Random
  Transition-Detection Blackouts in Markov Networks}, Physical Review
  Letters \textbf{136}, 247101 (2026). DOI:
  \href{https://doi.org/10.1103/p8yf-12yz}{\nolinkurl{10.1103/p8yf-12yz}}.
\item
  S. L. Hui and S. D. Walter, \emph{Estimating the Error Rates of
  Diagnostic Tests}, Biometrics \textbf{36}, 167-171 (1980). DOI:
  \href{https://doi.org/10.2307/2530508}{\nolinkurl{10.2307/2530508}}.
\item
  M. Q. Khan, L. M. Norris and L. Viola, \emph{Separate and efficient
  characterization of state-preparation and measurement errors using
  single-qubit operations}, Quantum Science and Technology \textbf{11},
  025051 (2026). DOI:
  \href{https://doi.org/10.1088/2058-9565/ae65d7}{\nolinkurl{10.1088/2058-9565/ae65d7}}.
\item
  C. J. Clopper and E. S. Pearson, \emph{The Use of Confidence or
  Fiducial Limits Illustrated in the Case of the Binomial}, Biometrika
  \textbf{26}, 404-413 (1934). DOI:
  \href{https://doi.org/10.1093/biomet/26.4.404}{\nolinkurl{10.1093/biomet/26.4.404}}.
\item
  X. Fan, I. Grama and Q. Liu, \emph{Exponential inequalities for
  martingales with applications}, Electronic Journal of Probability
  \textbf{20}, no. 1, 1-22 (2015). DOI:
  \href{https://doi.org/10.1214/EJP.v20-3496}{\nolinkurl{10.1214/EJP.v20-3496}}.
\item
  O. Naaman and J. Aumentado, \emph{Poisson transition rates from
  time-domain measurements with a finite bandwidth}, Physical Review
  Letters \textbf{96}, 100201 (2006). DOI:
  \href{https://doi.org/10.1103/PhysRevLett.96.100201}{\nolinkurl{10.1103/PhysRevLett.96.100201}}.
\end{enumerate}

\input{supplement.tex}

\clearpage
\noindent\textit{Public preprint and associated materials:} \url{https://doi.org/10.5281/zenodo.24585705}. The text and supplementary analyses above are compiled from the corresponding source files.
\end{document}

%% file: supplement.tex
\clearpage
\begingroup
\section*{Supplementary information}
\setcounter{section}{0}
\ifcsname theHsection\endcsname\renewcommand{\theHsection}{supp.\arabic{section}}\fi
\setcounter{subsection}{0}
\ifcsname theHsubsection\endcsname\renewcommand{\theHsubsection}{supp.\arabic{section}.\arabic{subsection}}\fi
\setcounter{equation}{0}
\ifcsname theHequation\endcsname\renewcommand{\theHequation}{supp.\arabic{equation}}\fi
\setcounter{figure}{0}
\ifcsname theHfigure\endcsname\renewcommand{\theHfigure}{supp.\arabic{figure}}\fi
\setcounter{table}{0}
\ifcsname theHtable\endcsname\renewcommand{\theHtable}{supp.\arabic{table}}\fi
\renewcommand{\thefigure}{S\arabic{figure}}\renewcommand{\thetable}{S\arabic{table}}

\begin{center}
Independent Researcher, Yangzhou, China\\
ORCID: 0009-0005-7165-0080
\end{center}

This supplement contains additional numerical design, comparison and diagnostic details. The article contains mathematical appendices S1--S10, including the proofs and definitions used here.

\subsection{N1. Fixed numerical example, acquisition selection and
interpretation}\label{s10.-fixed-numerical-example-acquisition-selection-and-interpretation}

\subsubsection{N1.1 The fixed physical and calibration
setting}\label{s10.1-the-unchanged-physical-and-calibration-setting}

The study fixes \(N=4\), \(R=1.5\), \(\rho=0.5\), \(K=4\),
\(\epsilon_x=\epsilon_{\rm reset}=0.005\) and original reference \(g_0=20\). Let the node controls be
\(\xi=(0,0.005,-0.005,0.005,0)\) and \(\zeta=(1,1,-\lambda_*,-\lambda_*)\),
with \(\lambda_*=0.46902426296319494\). In fine cell \(i=1,\ldots,4\),
the generated drive is

\[
\begin{aligned}
x(s_{i-1}+t)={}&\xi_{i-1}
+\frac{\xi_i-\xi_{i-1}}{h_0}t\\
&+\zeta_i\left(K-\frac{|\xi_i-\xi_{i-1}|}{h_0}\right)
\min(t,h_0-t),\qquad 0\le t\le h_0 .
\end{aligned}
\tag{N1}
\]

It contains two positive and then two negative triangular pulses. Its
negative-pulse scale was fixed before random sampling to close the
standardized population. Reset uses \(x=0\), within the stated
tolerance. The fine node populations are approximately
\((0.5,0.47132046,0.45192329,0.48048314,0.5)\), and the generated values are
\(Q^*=\Sigma^*\simeq0.03652323\). Closure and these true values serve
generation and audit; they are absent from the confidence-region input.

The periodic response laws are
\(\gamma_\uparrow(\phi)=20+\sin(3\pi\phi)\) and
\(\gamma_\downarrow(\phi)=20-\cos(5\pi\phi)\), with \(T_c=2\). The
inference input is an external bound \(\mathsf L_\uparrow=\mathsf L_\downarrow=5\pi\),
not the true hazard functions or their range \([19,21]\). The generated
channel has \(a=b=0.02\). Preparation error is \(0.05\) in each direction
in the baseline; the additional phase-varying case uses
\(0.05+0.03\sin(\pi\phi)\) and \(0.05+0.03\cos(\pi\phi)\). Those
probabilities are unknown to inference.

Calibration has 60,000 probes per direction, eight phase centers per
direction and \(\tau=0.06\). Its two reads per probe cost 240,000
readings. Calibration probes meet the independence and repeatability
assumptions of S2; main executions carry their physical and detector
states through successive reset/main cycles.

\subsubsection{N1.2 Eight schedules under two reading
budgets}\label{s10.2-eight-schedules-under-two-reading-budgets}

All eight subsets of the five control nodes that contain 0 and 4 are
eligible: \(04\), \(014\), \(024\), \(034\), \(0124\), \(0134\),
\(0234\) and \(01234\). Writing a schedule as its ordered node indices
is only an acquisition convention. It does not change the fine physical
drive or the control constraints.

For total reading budget \(B_{\rm read}\) and \(k=m+1\) retained
readings per execution,

\[
M=\frac{B_{\rm read}-240{,}000}{k}.
\tag{N2}
\]

\begin{longtable}[]{@{}
  >{\raggedleft\arraybackslash}p{(\columnwidth - 8\tabcolsep) * \real{0.2000}}
  >{\raggedleft\arraybackslash}p{(\columnwidth - 8\tabcolsep) * \real{0.2000}}
  >{\raggedleft\arraybackslash}p{(\columnwidth - 8\tabcolsep) * \real{0.2000}}
  >{\raggedleft\arraybackslash}p{(\columnwidth - 8\tabcolsep) * \real{0.2000}}
  >{\raggedleft\arraybackslash}p{(\columnwidth - 8\tabcolsep) * \real{0.2000}}@{}}
\caption{Main executions at each reading budget and number of retained times.}\\
\toprule\noalign{}
\begin{minipage}[b]{\linewidth}\raggedleft
Total readings
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedleft
Two readings
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedleft
Three readings
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedleft
Four readings
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedleft
Five readings
\end{minipage} \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
390,000 & 75,000 & 50,000 & 37,500 & 30,000 \\
615,000 & 187,500 & 125,000 & 93,750 & 75,000 \\
\end{longtable}

Table S1 lists main-execution counts; each total also includes 120,000 calibration probes.

For exact populations, refinement cannot weaken the motion bound. If
fine-interval mean velocities inside a merged group are
\(v_i^{\rm pop}=\mu_i^*/h_i\) and their duration-weighted mean is
\(\bar v^{\rm pop}\), its merging loss is

\[
4\sum_i\frac{(\mu_i^*)^2}{h_i}
-\frac{4(\sum_i\mu_i^*)^2}{\sum_i h_i}
=4\sum_i h_i(v_i^{\rm pop}-\bar v^{\rm pop})^2\ge0 .
\tag{N3}
\]

For this drive, \(024\) retains \(0.02465461\) of the motion bound,
compared with \(0.02555028\) for all five nodes: 96.49\% of the fine
motion bound, not 96.49\% of entropy production. Finite-data ranking
also depends on sample counts and uncertainty, so (N3) does not imply a
ranking under (N2).

Figure S1 summarizes the 16 budget/schedule combinations, each with 200 exploratory datasets. A fixed rule selects the largest empirical fifth percentile of
\(L_Q\), then breaks ties by the median, fewer readings and
lexicographic node order. A nonpositive best fifth percentile stops
progression. Both budgets selected \(024\). Independent confirmation
then fixed the selected, five-time and endpoint-only schemes at both
budgets, two selected equilibrium nulls, and the lower-budget selected
scheme with phase-varying preparation.

\begin{figure}
\centering
\includegraphics[width=0.79\textwidth,height=0.40\textheight,keepaspectratio]{figures/figS1_exploration.pdf}
\caption{Exploration of the fixed candidate schedules. Each bar is
computed from the declared exploratory datasets at the indicated total
reading budget. The drive and calibration design remain fixed. The
selected schedule is then evaluated on independent confirmation
datasets.}
\end{figure}

\subsubsection{N1.3 Confirmation and what its intervals
measure}\label{s10.3-confirmation-and-what-its-intervals-measure}

Each of the nine fixed scenarios contains 1,000 complete datasets, with
every zero and inconclusive outcome retained. Selected-scheme positive
counts are 1,000/1,000 at both budgets; five-time counts are 997/1,000
and 1,000/1,000; endpoint-only counts are zero. Both equilibrium nulls
give zero positive certificates, and the phase-varying preparation case
gives 1,000/1,000.

The selected heat lower-bound medians are \(0.00269836\) and
\(0.00364265\). The corresponding five-time medians are \(0.00038849\) and
\(0.00159955\). The true heat is \(0.03652323\); the table and distributions report lower bounds.

For a scenario, a Clopper-Pearson interval {[}S3{]} for the positive count
describes the probability that the complete procedure reports a positive
certificate in that synthetic scenario. It is separate from the
within-dataset thermodynamic coverage theorem. Main executions within a
dataset need not be independent for (S48); independent complete Monte
Carlo replicates justify the binomial performance calculation.

At a fixed replicate index, baseline scenarios share calibration.
Different main sample counts use independent main streams, while
scenarios sharing a physical model and main count can reuse their
records. The phase-varying preparation analysis reuses selected main
records with independent calibration. The scenario results are reported separately because some cases share records.

For each budget define the paired difference
\(\Delta_i=L_{Q,i}^{(3)}-L_{Q,i}^{(5)}\). The median differences are
\(0.00228148\) and \(0.00203609\), each with 1,000 strict wins. The exact
median intervals are \([0.002235762064,0.002331698766]\) and
\([0.001991279509,0.002079659845]\). They use order statistics 469 and 532
among the 1,000 sorted differences. For a continuous median, the
binomial rank coverage is
\(1-2P\{\operatorname{Bin}(1000,1/2)\le468\}=0.9537088\); with atoms, the
same bracket is conservative for a specified population median. It is
the median of paired differences, not the difference of marginal
medians. The comparison measures lower-bound strength separately from positive-detection frequency.

All reported heat and entropy lower values are below their generating
targets. The sufficient joint event for the three input confidence sets occurs in 981--984 datasets
per scenario, showing that the final conservative bound can remain valid
even when a primitive interval misses. These observations do not upgrade
the analytical 95\% guarantee.

\subsubsection{N1.4 External-response sensitivity and resource
scope}\label{s10.4-external-response-sensitivity-and-resource-scope}

A prespecified sensitivity calculation reuses the lower-budget selected
records while replacing the supplied \(5\pi\) Lipschitz bound by
\(2(5\pi)\) and \(4(5\pi)\). All variation bounds are satisfied by the same physical
response law. The three positive counts are 1,000, 1,000 and zero, and
heat lower-bound medians are \(0.00269836\), \(0.00066471\) and zero. This
changes information available to inference; it does not simulate a
detector with larger actual drift.

Reading cost, execution count and laboratory time are separate
objectives. Under the lower reading budget, \(024\) uses 50,000 main
executions plus 120,000 probes, whereas \(01234\) uses 30,000 plus
120,000. If both a main reset/drive cycle and a calibration probe are
allocated \(2/r\) seconds, basic serial dynamic times are
\(2(M+120{,}000)/r\). At \(r=100\,\mathrm{s}^{-1}\) these are 56.7 and
50.0 minutes, before additional preparation, waiting, switching and
communication costs. Such rates are scenario assumptions, not
measurements of a qualified device.

These comparisons evaluate lower certificates under the assumptions in article Section 2. Apparatus qualification is discussed in article Section 8.

\subsection{N2. Relation to prior work and claim
boundaries}\label{s11.-relation-to-prior-work-and-claim-boundaries}

Table S2 summarizes related work. The components have established precedents. Stochastic thermodynamics
supplies the entropy balance {[}S1{]}, finite-bandwidth observation
models motivate delayed detection {[}S2{]}, and stochastic speed limits
connect motion to entropy production {[}S5{]}. Time-dependent entropy
inference and estimation from moments already study information in
nonequilibrium trajectories {[}S6,S7{]}. Noisy-record and
coarse-observation methods already demonstrate important resolution and
statistical trade-offs {[}S8-S10{]}. Separating preparation and
reporting errors also has precedents in latent diagnostic models and
quantum calibration {[}S11,S12{]}. Optimizing entropy over hidden models
compatible with measured statistics is also established {[}S15{]}.

The specific result here is the complete finite-data chain under S1: a
paired-table channel enclosure with unknown phase-dependent preparation;
a phase-window survival and regularity envelope; a conditional
reset/response identity; and explicit support witnesses for a common
standardized heat and entropy target. The budget comparison evaluates
this one complete procedure over its declared candidate set.

\begin{longtable}[]{@{}
  >{\raggedright\arraybackslash}p{(\columnwidth - 4\tabcolsep) * \real{0.3333}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 4\tabcolsep) * \real{0.3333}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 4\tabcolsep) * \real{0.3333}}@{}}
\caption{Comparison with related prior work.}\\
\toprule\noalign{}
\begin{minipage}[b]{\linewidth}\raggedright
Prior framework
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Relevant established result
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Scope relative to this construction
\end{minipage} \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
Naaman and Aumentado {[}S2{]} & Finite-bandwidth two-state observation
changes measured transitions. & Motivates a dynamic detector; does not
provide this finite-probe calibration-to-heat guarantee. \\
Shiraishi, Funo and Saito {[}S5{]} & Motion and entropy production
constrain stochastic evolution. & Supplies the broader physical context;
the binary inequality and finite-data witnesses are derived explicitly
here. \\
Otsubo et al.; Singh and Proesmans {[}S6,S7{]} & Time-dependent entropy
can be inferred from trajectories or moments, with sampling and noise
considerations. & Inputs and noise assumptions differ; no claim that
time-dependent inference or data splitting originates here. \\
Fritz, Ertel and Seifert {[}S8{]} & Finite resolution and statistics
affect entropy estimation. & Their temporal binning retains event
information different from the delayed snapshot model used here. \\
Gingrich et al. {[}S9{]} & Noisy observations can yield nonmonotonic
inferred bounds versus observation rate. & Their instantaneous reporting
model and observation-rate comparison differ from this
finite-calibration reading budget. \\
Blom et al. {[}S10{]} & Sparse spatial milestones can improve
dissipation inference with statistical trade-offs. & Spatial milestoning
differs from choosing fixed observation times; sparse improvement is not
a general novelty claim here. \\
Hui and Walter {[}S11{]} & Multiple diagnostic observations can separate
unknown test errors and latent prevalence under model restrictions. &
The one-way paired detector tables and transported response envelope are
different restrictions and targets. \\
Khan, Norris and Viola {[}S12{]} & Preparation and measurement errors
can be characterized separately using structured quantum operations. &
Their framework includes additional postmeasurement parameters and concerns quantum operations. \\
Harunari, Fiore and Barato {[}S16{]} & Entropy inference from visible transitions in periodically driven systems. & The phase-averaged estimate enters a bound with an extra nonnegative term; the observation model and finite-data target differ. \\
Bebon and Godec {[}S17{]} & Nonasymptotic confidence intervals for stationary means of currents in geometrically ergodic, time-homogeneous diffusions. & Stationary-current targets and observed diffusion trajectories differ from the present driven jump and calibration model. \\
Maier, Häsler and Seifert {[}S18{]} & Unknown random detection blackouts and recovery of thermodynamic bounds. & The principal results use infinite statistics; the present model propagates finite calibration and main sampling jointly. \\
Skinner and Dunkel {[}S15{]} & Minimizing entropy production over stationary hidden
Markov models compatible with waiting-time moments gives a lower bound. & The
compatible-model principle and finite-data investigations precede this
work; the calibrated population region and joint confidence construction
differ. \\
\end{longtable}

Interpretation of irreversibility after coarse observation also depends
on the observation and time-reversal model, as illustrated by the
exchange in {[}S13,S14{]}. Here the guarantee follows from an explicit
physical population equation and observation bridge. No universal claim
about arbitrary noisy or coarse-grained records is required.

\subsection{N3. Post hoc information-bottleneck
diagnostic}\label{s12.-post-hoc-information-bottleneck-diagnostic}

This diagnostic reuses all 1,000 lower-budget \(024\) confirmation
datasets, including the 17 outside the original joint event for the three input confidence sets.
Its finite analysis list was fixed after the confirmation results and
before diagnostic computation. It creates no new random samples,
schedule selection or independent confirmation.

For each saved final heat witness \((y,\kappa)\), set
\(w=y+\kappa\mathbf1\), \(\widetilde c=Pc\), \(\widetilde F=PF\) and
\(\widetilde v=Pv\). Choose the single channel corner \((a_c,b_c)\)
minimizing the complete data support, including the radius term. With
\(d_c=1-a_c-b_c\) and \(o_c=(a_c-b_c)/2\), the unrounded witness has the
exact ledger

\[
\begin{aligned}
H_{\rm raw}={}&\frac{A_0}{d_c}w^\mathsf T\bar T
-\frac{A_0o_c}{d_c}w^\mathsf T\widetilde c
-\frac{A_0}{d_c}|w|^\mathsf Tr\\
&-(J_{\rm ctl}+J_{\rm rsp})\|\widetilde F^\mathsf Tw\|_1\\
&-(C_{\rm decay}+C_{\rm ctl}+C_{\rm rsp})
|\widetilde v^\mathsf Tw|\\
&-\sum_jh_jy_j^2/16-\log\cosh(\kappa/2).
\end{aligned}
\tag{N4}
\]

With $A_{\rm rsp}=A_0\delta_g\bar m$ as defined in article (S29), the components separate exactly as

\[
\begin{aligned}
J_{\rm ctl}&=\frac{\epsilon_x}{4g_0}(1-e^{-g_0h_0})
+\frac K{4g_0^2}(1-e^{-g_0h_0/2})^2,\\
J_{\rm rsp}&=\frac{A_{\rm rsp}}{g_0}(1-e^{-g_0h_0}),\\
C_{\rm decay}&=(1-1/(2g_0))e^{-g_0\rho},\\
C_{\rm ctl}&=\frac{b_{\rm reset}}{g_0}(1-e^{-g_0\rho}),\qquad
C_{\rm rsp}=A_0\delta_g I_r .
\end{aligned}
\tag{N5}
\]

The channel-offset term is signed. The control terms reflect waveform uncertainty, whereas the response terms reflect detector uncertainty. The final quadratic and log-cosh terms arise from the thermodynamic inequalities. Clipping and rounding are recorded separately; the arithmetic mean preserves the additive accounting.

A separate midpoint-channel allocation is reference and order dependent.
Let \(f_r(a,b)\) be the first line of (N4), with \(f_0\) its
zero-radius algebraic counterpart and \(q_m\) the channel midpoint.
Main-first deductions are \(f_0(q_m)-f_r(q_m)\) and
\(f_r(q_m)-\min f_r\). Channel-first deductions are
\(f_0(q_m)-\min f_0\) and \(\min f_0-\min f_r\). The minima use the
original corners. These nonnegative differences have the same combined
value, but are not unique causal attributions. Using \(f_0\) in this
subtraction does not make a noisy observed mean exact.

Seven separate model-informed comparisons start from the original
analysis:

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  Supply the record-specific average conditional main mean and set its
  radius to zero together; reconstruct that mean from the archived
  hidden pre-reset counts and saved conditional kernels.
\item
  Supply the true snapshot channel, retaining the original operational
  envelope.
\item
  Supply that channel and propagate it through the same finite phase
  counts to recompute the envelope and nuisance bounds.
\item
  Supply only the true operational hazard range \([19,21]\), not the
  full response functions.
\item
  Replace the four forcing intervals by the true \(\bar\omega\),
  retaining the nonzero affine shift \(PF\bar\omega\).
\item
  Replace the reset interval by the true \(\bar C_0\), retaining
  \(Pv\bar C_0\).
\item
  Evaluate the perfect physical-node heat-motion functional in (S44). It
  is neither true heat nor a universal ceiling for dissipation
  estimators.
\end{enumerate}

The true coordinates in items 5--6 follow from the saved kernels:
\(C_i=(p_i-1/2)-A_0(z_i-1/2)\) and \(\omega_i=C_i-e^{-g_0h_0}C_{i-1}\),
with \(C_0\) evaluated after reset and conditional values weighted by
the original pre-reset state frequencies. Items 1-6 retain zero and the
saved witness while proposing new directions; explicit support
reevaluation determines every output. Containment and envelope shrinkage
are checked per record before asserting nesting.

The largest ledger discrepancy is \(6.94\times10^{-18}\). Mean
deductions are \(0.003782\) for response forcing, \(0.002534\) for
main-data radii, \(0.000981\) for response-related reset allowance and
\(0.000941\) for control forcing. The baseline median \(0.002698\) becomes
\(0.006026\) with the exact conditional mean and \(0.009185\) with the
known hazard range. The perfect-node functional is \(0.024655\), below
true heat \(0.036523\). These nonadditive, truth-informed diagnostics characterize the information dependence of the bound in this model; the formal confidence procedure remains unchanged.

\subsection{N4. Additional fixed-schedule analyses and new scenario}
The two stronger five-acquired/three-analyzed comparisons use the original five-read records, fixed nodes 0,2,4, original execution counts 30,000 and 75,000, and native sums and squared sums for pairs (0,2), (2,4), and (0,4). The three-time acquisition comparison uses the same calibrated channel event and main event allocation. No model-truth columns enter inference. The original fixed reference was 20; the alternative midpoint is calculated from each calibration envelope. The additional reference, control-tolerance and 16-phase comparisons are exploratory diagnostics on the original low-budget main data. The 16-phase calibration is independently simulated at unchanged probe count. Full-precision summaries and all derived per-record results are in the numerical archive.

For the new scenario set all four triangular pulse signs positive, preserve the original alternating node offsets, and set \(a=0.01,b=0.03\). The model, fixed plan, main and paired calibration counts, independent truth checks and inference output are provided in the numerical archive. Its 1,000 newly generated main datasets and calibration datasets use new random seeds, distinct from the earlier confirmation. The primary quantities are the heat and entropy lower bounds and their joint coverage audit. The inference uses only the three native selected pair statistics and calibration counts; simulated truth and latent states are used afterward to audit the primitive events. The report includes all outcomes. The observed joint event for the three input confidence sets holds for 980 records, and the final heat/entropy lower bounds cover their targets in all 1,000. Both lower bounds are positive in all datasets.

\subsection{N5. Bounded departures and statistical comparison}
The results in Tables S3--S4 use 50,000 main executions at three retained times and 120,000 two-read probes, totaling 390,000 reads. The physical drive and reset conditions are those in the article and N1. Corrective rates remain in $[19,21]$. In each new scenario the two matched-departure intensities vary with phase, as $\eta(0.75+0.25\sin(\pi\phi))$ and $\eta(0.75+0.25\cos(\pi\phi))$. The generating curves are not passed to inference, only $\eta$. Four scenarios and separate random streams were fixed before sampling. Recovery refinement was designed after the initial analysis and applied post hoc to those four datasets; the subsequent confirmation fixed its three calibration passes and generated new streams. No data sets or zero outcomes are discarded.

\begin{table}[htbp]\centering\small
\caption{Heat lower bounds (median, in $k_BT$) and positive certificates out of 1,000 datasets. The initial extension and recovery refinement use the same data in the first four rows.}
\begin{tabular}{lrrrr}\toprule
Scenario & Initial median & Positive & Refined median & Positive\\\midrule
Closed, $\eta=0.1$ & $5.754\times10^{-5}$ & 941 & $4.787\times10^{-4}$ & 1,000\\
Closed, $\eta=0.3$ & 0 & 0 & 0 & 0\\
Null, $\eta=0.3$ & 0 & 0 & 0 & 0\\
Nonclosing, $\eta=0.1$ & $2.085\times10^{-3}$ & 1,000 & $3.003\times10^{-3}$ & 1,000\\\bottomrule
\end{tabular}
\end{table}
The closed truth is $Q^*=\Sigma^*=0.03652323$ in thermal units. The nonclosed truth is $Q^*=0.04311877$, $\Sigma^*=0.03303297$, with asymmetric readout $a=0.01,b=0.03$. The null truth is zero. For each procedure, the final heat and entropy lower bounds cover their generated targets in all 1,000 replicates of each of these four scenarios. The large departure-bound case illustrates inconclusiveness, not failure of coverage.

\begin{table}[htbp]\centering\small
\caption{Independent-seed confirmation after locking the recovery rule. The last row is the subsequent matched-bound equilibrium check. The last column is the two-sided exact 95\% binomial interval for the probability of a positive certificate in the specified model.}
\begin{tabular}{lrrl}\toprule
Scenario & Median heat lower bound & Positive & Interval\\\midrule
Closed, $\eta=0.1$ & $5.014\times10^{-4}$ & 1,000 & $[0.996318,1]$\\
Null, $\eta=0.3$ & 0 & 0 & $[0,0.003682]$\\
Null, $\eta=0.1$ & 0 & 0 & $[0,0.003682]$\\\bottomrule
\end{tabular}
\end{table}
Both lower bounds cover their generated targets in all 1,000 datasets in each confirmation scenario. In the matched equilibrium test the joint event for the three actual-input confidence sets occurs in 977 datasets, and the widened shadow-enclosure and main-data event occurs in 985 datasets; all calibrations are usable. The prespecified performance targets are a detection-probability interval lower endpoint of at least 0.95 and a false-positive-probability interval upper endpoint of at most 0.05. Both are met in the stated synthetic scenarios. The additional null at $\eta=0.1$ matches the positive-drive confirmation in channel, departure bound and reading budget. It uses a new fixed random stream and the unchanged three-pass calibration procedure.

\subsubsection{N5.1 Comparison of statistical methods}
The joint martingale method uses the radius in article Eq. (8), derived from the bounded-observation exponential inequality {[}S4, Eq. (4.12){]}. The conditional Hoeffding comparator keeps the same calibration set and deterministic corrections, changing only the main radius to the conditional Hoeffding radius in article Appendix S10.3, used to obtain Eq. (18). The plug-in Wald comparator uses the pooled paired-table channel point estimate and phasewise survival point estimates (expanded by the same Lipschitz allowance), and a Bonferroni-normal sample-standard-error radius. It does not propagate calibration sampling uncertainty or establish the conditional main-data guarantee. On departure scenarios it deliberately ignores departures. It is a transparent reference calculation, not a general bootstrap or likelihood analysis.
\begin{table}[htbp]\centering\small
\caption{Median heat lower values on archived no-departure data, in $k_BT$. All methods use the same observed records and control constraints.}
\begin{tabular}{lrrr}\toprule
Scenario & Joint martingale & Joint Hoeffding & Plug-in Wald\\\midrule
Closed & 0.00293149 & 0.000633888 & 0.00738959\\
Nonclosing & 0.00546390 & 0.00126785 & 0.01123686\\
Null & 0 & 0 & 0\\\bottomrule
\end{tabular}
\end{table}
In the three zero-departure scenarios in Table S5, all three methods cover their generated heat and entropy targets in all 1,000 datasets, with no positive equilibrium certificates. Table S6 reports the four original departure scenarios separately, using the initial extension rather than the later refinement. The plug-in method gives larger values and empirically covers the generated targets in these scenarios, whereas only the two joint methods have the stated coverage proof. The martingale radius retains more signal than the range-only radius; for the initial $\eta=0.1$ closed-drive extension the positive counts are 941 versus 1.

\begin{table}[htbp]\centering\small
\caption{Original departure scenarios: median heat lower values in $10^{-3}k_BT$; positive counts out of 1,000 in parentheses. Each of the four procedures covered the generated targets in all replicates.}\label{tab:departure_methods}
\begin{tabular}{@{}lrrrr@{}}\toprule
Scenario & Initial joint & Ignore departures & Hoeffding & Point/Wald\\\midrule
Closed, $\eta=0.1$ & 0.05754 (941) & 2.710 (1,000) & 0 (1) & 7.012 (1,000)\\
Closed, $\eta=0.3$ & 0 (0) & 2.505 (1,000) & 0 (0) & 6.649 (1,000)\\
Null, $\eta=0.3$ & 0 (0) & 0 (0) & 0 (0) & 0 (0)\\
Nonclosing, $\eta=0.1$ & 2.085 (1,000) & 5.444 (1,000) & 0.06197 (934) & 11.25 (1,000)\\\bottomrule
\end{tabular}\end{table}

For a deliberately misspecified instantaneous-detector comparator, let $\hat a,\hat b$ be the same point-calibration estimates and $\hat d=1-\hat a-\hat b$. For the retained coefficient $\tilde c_j=(Pc)_j$ of article Sections 4.1--4.2, set $m_j=[\bar T_j-\tilde c_j(\hat a-\hat b)/2]/\hat d$ and $r_j^{\rm W}$ to the Bonferroni-Wald main-data radius. Ignoring detector dynamics and residual reset corrections gives the candidate $4\sum_j[|m_j|-r_j^{\rm W}/\hat d]_+^2/h_j$ (zero if contrast is unusable). This is a misspecified-model diagnostic rather than a guaranteed lower confidence bound. In 1,000 matched equilibrium datasets at $\eta=0.1$ it reports 21 positives; in the original equilibrium datasets at $\eta=0.3$ it reports 38, whereas the refined joint method reports none in either case. The observed coverages 97.9\% and 96.2\% do not establish undercoverage relative to 95\%. All records remain in the denominator. This comparison differs from the point/Wald comparator that retains the deterministic allowances in Tables S5--S6.

\subsubsection{N5.2 Numerical records and reproducibility}
The seven bounded-departure cases store the generating transition kernels, paired calibration counts, fixed random seeds, native contrast sufficient statistics, computed lower bounds and truth checks in the numerical archive. The original-data statistical comparisons use the same archived main and calibration records as the zero-departure analyses. The separate refinement and confirmation plans identify the data streams and processing rules. In the original six scenarios, an alternate numerical implementation (scalar quadrature for clamp pairs and a separately constructed four-state generator with RK45 integration) agrees with the generating probabilities within \(6.41\times10^{-14}\) and the main transition kernels within \(4.51\times10^{-14}\). The maximal response identity residual is \(4.23\times10^{-15}\), and the direct reconstruction of the sufficient statistics agrees within \(9.10\times10^{-12}\). These are floating-point checks. The exact-arithmetic coverage result follows from the proofs in the article; numerical validation does not replace the confidence theorem.

\subsection{References}\label{supp:references}
\footnotesize

{[}S1{]} U. Seifert, \emph{Entropy Production along a Stochastic
Trajectory and an Integral Fluctuation Theorem}, Physical Review Letters
\textbf{95}, 040602 (2005). DOI:
\href{https://doi.org/10.1103/PhysRevLett.95.040602}{\nolinkurl{10.1103/PhysRevLett.95.040602}}.

{[}S2{]} O. Naaman and J. Aumentado, \emph{Poisson transition rates from
time-domain measurements with a finite bandwidth}, Physical Review Letters
\textbf{96}, 100201 (2006). DOI:
\href{https://doi.org/10.1103/PhysRevLett.96.100201}{\nolinkurl{10.1103/PhysRevLett.96.100201}}.

{[}S3{]} C. J. Clopper and E. S. Pearson, \emph{The Use of Confidence or
Fiducial Limits Illustrated in the Case of the Binomial}, Biometrika
\textbf{26}, 404-413 (1934). DOI:
\href{https://doi.org/10.1093/biomet/26.4.404}{\nolinkurl{10.1093/biomet/26.4.404}}.

{[}S4{]} X. Fan, I. Grama and Q. Liu, \emph{Exponential inequalities for
martingales with applications}, Electronic Journal of Probability
\textbf{20}, no. 1, 1-22 (2015). DOI:
\href{https://doi.org/10.1214/EJP.v20-3496}{\nolinkurl{10.1214/EJP.v20-3496}}.

{[}S5{]} N. Shiraishi, K. Funo and K. Saito, \emph{Speed Limit for
Classical Stochastic Processes}, Physical Review Letters \textbf{121},
070601 (2018). DOI:
\href{https://doi.org/10.1103/PhysRevLett.121.070601}{\nolinkurl{10.1103/PhysRevLett.121.070601}}.

{[}S6{]} S. Otsubo, S. K. Manikandan, T. Sagawa and S. Krishnamurthy,
\emph{Estimating time-dependent entropy production from non-equilibrium
trajectories}, Communications Physics \textbf{5}, 11 (2022). DOI:
\href{https://doi.org/10.1038/s42005-021-00787-x}{\nolinkurl{10.1038/s42005-021-00787-x}}.

{[}S7{]} P. Singh and K. Proesmans, \emph{Inferring entropy production
from time-dependent moments}, Communications Physics \textbf{7}, 231
(2024). DOI:
\href{https://doi.org/10.1038/s42005-024-01725-3}{\nolinkurl{10.1038/s42005-024-01725-3}}.

{[}S8{]} J. H. Fritz, B. Ertel and U. Seifert, \emph{Entropy estimation
for partially accessible Markov networks based on imperfect
observations: Role of finite resolution and finite statistics}, Physical
Review E \textbf{111}, 044106 (2025). DOI:
\href{https://doi.org/10.1103/PhysRevE.111.044106}{\nolinkurl{10.1103/PhysRevE.111.044106}}.

{[}S9{]} T. R. Gingrich, O. A. Igoshin, A. B. Kolomeisky and D. E.
Makarov, \emph{Thermodynamic inference from noisy single-molecule time
series}, Journal of Chemical Physics \textbf{165}, 124124 (2026). DOI:
\href{https://doi.org/10.1063/5.0354355}{\nolinkurl{10.1063/5.0354355}}.

{[}S10{]} K. Blom, K. Song, E. Vouga, A. Godec and D. E. Makarov,
\emph{Milestoning estimators of dissipation in systems observed at a
coarse resolution}, Proceedings of the National Academy of Sciences
\textbf{121}, e2318333121 (2024). DOI:
\href{https://doi.org/10.1073/pnas.2318333121}{\nolinkurl{10.1073/pnas.2318333121}}.

{[}S11{]} S. L. Hui and S. D. Walter, \emph{Estimating the Error Rates
of Diagnostic Tests}, Biometrics \textbf{36}, 167-171 (1980). DOI:
\href{https://doi.org/10.2307/2530508}{\nolinkurl{10.2307/2530508}}.

{[}S12{]} M. Q. Khan, L. M. Norris and L. Viola, \emph{Separate and
efficient characterization of state-preparation and measurement errors
using single-qubit operations}, Quantum Science and Technology
\textbf{11}, 025051 (2026). DOI:
\href{https://doi.org/10.1088/2058-9565/ae65d7}{\nolinkurl{10.1088/2058-9565/ae65d7}}.

{[}S13{]} D. Hartich and A. Godec, \emph{Comment on Inferring broken
detailed balance in the absence of observable currents}, Nature
Communications \textbf{15}, 8678 (2024). DOI:
\href{https://doi.org/10.1038/s41467-024-52602-0}{\nolinkurl{10.1038/s41467-024-52602-0}}.

{[}S14{]} G. Bisker, I. A. Martínez, J. M. Horowitz and J. M. R.
Parrondo, \emph{Reply to: Comment on Inferring broken detailed balance
in the absence of observable currents}, Nature Communications
\textbf{15}, 8679 (2024). DOI:
\href{https://doi.org/10.1038/s41467-024-52603-z}{\nolinkurl{10.1038/s41467-024-52603-z}}.

{[}S15{]} D. J. Skinner and J. Dunkel, \emph{Estimating Entropy
Production from Waiting Time Distributions}, Physical Review Letters
\textbf{127}, 198101 (2021). DOI:
\href{https://doi.org/10.1103/PhysRevLett.127.198101}{\nolinkurl{10.1103/PhysRevLett.127.198101}}.

{[}S16{]} P. E. Harunari, C. E. Fiore and A. C. Barato, \emph{Inference of entropy production for periodically driven systems}, Physical Review E \textbf{110}, 064126 (2024). DOI: \href{https://doi.org/10.1103/PhysRevE.110.064126}{\nolinkurl{10.1103/PhysRevE.110.064126}}.

{[}S17{]} R. Bebon and A. Godec, \emph{Thermodynamic Concentration Inequalities: Controlling Uncertainty in Finite-Time and Small-Sample Thermodynamic Inference}, \url{https://arxiv.org/abs/2609.04162} (2026), preprint.

{[}S18{]} A. M. Maier, B. Häsler and U. Seifert, \emph{Compensating Random Transition-Detection Blackouts in Markov Networks}, Physical Review Letters \textbf{136}, 247101 (2026). DOI: \href{https://doi.org/10.1103/p8yf-12yz}{\nolinkurl{10.1103/p8yf-12yz}}.

\clearpage
\endgroup